\documentclass[11pt,a4paper]{article}
\usepackage[left=26mm,right=26mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,fancyhdr,microtype,xcolor,hyperref}

\definecolor{ink}{HTML}{17334B}
\definecolor{accent}{HTML}{006861}
\hypersetup{pdfauthor={Jianwei Li},colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdftitle={Faster Exact QR Decomposition and Gram\textendash{}Schmidt Orthogonalization over the Integers: Applications to Size Reduction and Loose Reduction}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.2ex plus -.4ex minus -.2ex}{.9ex}{\Large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-1.8ex plus -.2ex minus -.2ex}{.7ex}{\large\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{plainpaper}{6pt}{5pt}{\itshape}{}{\bfseries\color{ink}}{.}{.6em}{}
\theoremstyle{plainpaper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\lead}[1]{\par\noindent\textbf{\color{ink}#1}\enspace}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\so}{\widetilde O}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\nrm}[1]{\lVert #1\rVert_2}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\softline}{\par\smallskip{\color{accent}\hrule height .6pt}\smallskip}
\newcommand{\ctr}{\operatorname{ctr}}
\newcommand{\mx}[1]{\lVert #1\rVert_{\max}}
\newcommand{\den}{\operatorname{den}}
\newcommand{\bit}{\ell}
\newcommand{\gramht}{H_{\mathrm G}}
\hypersetup{bookmarksopen=true,bookmarksopenlevel=1,bookmarksnumbered=true,
 pdfsubject={Deterministic bit complexity for explicit factors and reduced bases},
 pdfkeywords={integer matrices, exact QR, Gram-Schmidt, size reduction, loose reduction}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Faster Exact QR Decomposition and\\[3pt]
Gram--Schmidt Orthogonalization\\[3pt]
over the Integers\par}
\smallskip
{\large\color{accent}Applications to Size Reduction and Loose Reduction\par}
\medskip
{\large Jianwei Li\par}
{\small\href{mailto:lijianweithu@gmail.com}{\nolinkurl{lijianweithu@gmail.com}}\par}
\smallskip
{\small 28 December 2026\par}
\end{center}
\begin{abstract}
For an $m\times n$ integer matrix with independent columns and $b$-bit entries, we compute fraction-free QR, normalized thin QR and rational Gram--Schmidt orthogonalization (GSO) together in $\so(mn^2b)$ deterministic bit operations. With fixed column order and separately encoded entries, this is worst-case optimal up to polylogarithmic factors for each factorization. We store each normalized entry by its sign and reduced square.

For unknown rank $r\ge1$, we compute the compact factors in the original order in $\so_\varepsilon((mnr^{\theta-2}+(m+n)r^2)b)$ bit operations, where $\theta=9/4+\varepsilon$ for fixed $0<\varepsilon<3/4$. A block projection algorithm reduces the full-rank cost to $\so_\varepsilon(mn^{\theta-1}b)$ when every leading Gram determinant has $O(b+\log m)$ bits.

We encode projected inner products by pairings on finite abelian groups. Reversing projections gives size reduction and sharing them gives loose reduction. For square inputs, both take $\so(n^3b)$ bit operations, with $b$ bounding both inputs in loose reduction. The respective transformation and rounding matrices can each require $\Omega(n^3b)$ bits.

For the reduced basis alone, both algorithms take $\so_\varepsilon(n^\theta(h+\lambda))$ bit operations, where $h=b+\ceil{\log_2(2n)}$ and $\lambda$ measures the average bit length of intermediate denominators. Neither algorithm needs $\lambda$ in advance. A uniform subcubic bound remains open.
\end{abstract}
{\small\noindent\textbf{Keywords.} Exact QR, Gram--Schmidt, size reduction, loose reduction, bit complexity.\par}

\section{Introduction}
An $n\times n$ matrix over $\{-1,0,1\}$ takes $O(n^2)$ bits to store. Its Gram--Schmidt vectors can require $\Omega(n^3\log n)$ bits even in lowest terms. On the same inputs, the reduced denominators of the squared entries of the orthonormal factor $Q$ require that many bits.

To our knowledge, this is the first deterministic algorithm to match the worst-case output size of each exact factorization up to polylogarithmic factors for full column rank, fixed column order and separate binary encoding of the entries.

Let $A=[a_1,\ldots,a_n]\in\Z^{m\times n}$ have independent columns. Gram--Schmidt orthogonalization subtracts from each $a_j$ its projection onto the span of the preceding columns, giving
\begin{equation}\label{eq:gs}
 w_j=a_j-\sum_{i<j}u_{ij}w_i,\qquad
 u_{ij}=\frac{w_i\tr a_j}{\nu_i},\qquad
 \nu_i=w_i\tr w_i .
\end{equation}
Set $W=[w_1,\ldots,w_n]$ and $V=\diag(\nu_1,\ldots,\nu_n)$, and let $U$ be unit upper triangular with entries $u_{ij}$ above the diagonal. Then
\[
 A=WU,\qquad W\tr W=V,\qquad Q=WV^{-1/2},\qquad R=V^{1/2}U.
\]
Thus $A=QR$ with positive diagonal in $R$. The rational factors $W,U,V$ determine the signs and reduced squares of all entries of $Q$ and $R$.

\subsection{Main results}
We write $\log$ for the binary logarithm and use the size parameters
\[
 b=\max\{1,\ceil{\log_2(1+\|A\|_{\max})}\},\quad
 h=b+\ceil{\log_2(2m)},\quad \|A\|_{\max}=\max_{i,j}|A_{ij}|.
\]
We use a logarithmic-cost random-access machine and count addressing and data movement. The notation $\so$ suppresses polylogarithmic factors in dimensions, bit bounds and precision. Subscripts indicate dependence of constants. We reduce fractions to lowest terms with positive denominators and store diagonal matrices by their diagonals.

\begin{theorem}[Exact QR and Gram--Schmidt]\label{thm:main}
Let $A\in\Z^{m\times n}$ have full column rank, with $1\le n\le m$. A deterministic algorithm computes the following two factorizations together in $\so(mn^2b)$ bit operations, using $\so(mnb)$ bits of working space with streamed output.
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}\setlength{\topsep}{3pt}
\item A fraction-free QR decomposition with $Z\in\Z^{m\times n}$, upper triangular $T\in\Z^{n\times n}$ and positive diagonal $D\in\Z^{n\times n}$ such that
\begin{equation}\label{eq:qr}
 Z\tr Z=D,\qquad Z\tr A=T,\qquad A=ZD^{-1}T.
\end{equation}
For $A_j=[a_1,\ldots,a_j]$, the diagonal entry $T_{jj}$ equals $\det(A_j\tr A_j)$.
\item The rational GSO factorization $A=WU$ and the squared norms $V=W\tr W$ from \eqref{eq:gs}, including all projection coefficients in $U$.
\end{enumerate}
The normalized thin QR factors are $Q=ZD^{-1/2}$ and $R=D^{-1/2}T$.
\end{theorem}

\lead{Worst-case optimality.} For $m\ge n\ge64$ and $b\ge1$, the inputs of Theorem~\ref{thm:lower} force $\Omega(mn^2h)$ bits each for $Z$ and $W$, even after making the columns of $Z$ primitive and reducing the entries of $W$ to lowest terms. The same inputs force $\Omega(mn^2h)$ bits for $Q$ and $\Omega(n^3h)$ for $R$ (Corollary~\ref{cor:normalized}). Thus each factorization has worst-case bit complexity
\[
    \widetilde\Theta(mn^2b)\quad\text{for full column rank},\qquad
    \widetilde\Theta(n^3b)\quad\text{for nonsingular square matrices}.
\]
These bounds assume fixed column order and separate binary encoding of the entries.

\lead{Comparison with earlier work.} On square inputs, Storjohann's method~\cite{Sto96,Sto} takes $\so(n^{13/4+\varepsilon}b)$ bit operations using Pass~\cite{Pass} for fixed $\varepsilon>0$, or $\so(n^{13/4+o(1)}b)$ using Ye and Zhang~\cite{yz}. Section~\ref{sec:sto} derives both estimates. Theorem~\ref{thm:main} achieves the cubic bound without fast matrix multiplication.

\lead{Rank and Gram determinants.} Put $\theta=9/4+\varepsilon$ for fixed $0<\varepsilon<3/4$. For unknown rank $r\ge1$, Theorem~\ref{thm:rank} combines Zhou and Wang's ordered rank profile~\cite{ZW} with our projections. It gives $\so_\varepsilon((mn r^{\theta-2}+(m+n)r^2)b)$ bit operations. For full column rank the profile is known. If $\gramht$ is $h$ plus the largest bit length of a leading Gram determinant, we obtain $\so_\varepsilon(m\min\{n^2b,n^{\theta-1}\gramht\})$ without knowing $\gramht$ in advance.

\lead{Size reduction.}
Theorem~\ref{thm:reduction} returns the basis $AS$, the unit upper triangular integer transformation $S$ and the rational matrix $\widehat U=US$ with entries in $[-1/2,1/2)$ above the diagonal. The columns of $AS=W\widehat U$ have the same Gram--Schmidt vectors as those of $A$.

\lead{Loose reduction.}
Given a reference support $A$ and a basis $B$ with $A=BH$ for integral upper triangular $H$, Theorem~\ref{thm:loose} returns $C=B-AY$. It can also return $X=H^{-1}$ and $Y$. Above the diagonal, $Y$ rounds $X$ to the nearest integer, with ties rounded down. All other entries of $Y$ vanish. The change of basis from $B$ to $C$ is $I-HY$.

\lead{Cost of the two reductions.}
For fixed $0<\varepsilon<3/4$, each reduction costs $\so((n^3+mn^{1.25+\varepsilon})b)$ bit operations, where $b$ bounds both inputs in loose reduction. For square inputs this bound is optimal up to polylogarithmic factors when the output includes $S$ or $Y$, respectively.

\lead{The basis alone.}
On square inputs, Theorem~\ref{thm:basis} gives $\so(n^{9/4+\varepsilon}(h+\lambda))$ bit operations for the reduced basis alone. Section~\ref{sec:parameters} defines $\lambda$ for each reduction. The examples in Section~\ref{sec:cases} show that $\lambda$ can vanish even when $S$ and $Y$ each require $\Omega(n^3b)$ bits.

\subsection{How the algorithms use projections}
At each pivot we need only the next projected column and its inner products with the input columns. We scale these entries into $(-1/2,1/2)$ and represent them modulo one by pairings of row and column elements in a finite abelian group $\cG$. Centering recovers each entry exactly.

\lead{Relation to matrix inversion.} Our inversion algorithm~\cite[Section~3.2, Lemma~10]{LiInv} controls the order of the residual image modulo one by removing large cyclic subgroups. In QR each pivot specifies the subgroup to remove, and the maps must preserve the pairings.

For finite abelian $p$-groups, Dutta and Prasad~\cite[Lemmas~3.1 and~5.3]{DP} give the criterion for eliminating dominated coordinates. In their work on Weil representations they pair an automorphism with its inverse dual~\cite[proof of Theorem~4.5]{DPWeil}. Goldsmith and Gong~\cite[Proposition~3.1]{GG} give the cyclic factors of the quotient on the retained coordinates. Agarwal et al.~\cite[Algorithm~3.1]{ACGK} compute the same exponents.

\lead{Contribution of Lemma~\ref{lem:kernel}.} Given a product $\cG$ of cyclic groups and any $y\in\cG$, we construct coordinates that preserve the classical pairing between $y^\perp$ and $\cG/\langle y\rangle$. Our deterministic algorithm takes $\so(L)$ bit operations without prime factorization, where $L=1+\ceil{\log_2|\cG|}$. The same bound holds per element for evaluating either map, inverting the map on $y^\perp$ or lifting a quotient class to a representative in $\cG$.

Each projection adds a cyclic factor. The zero pivot column and row allow two successive restrictions with the roles reversed. The first preserves the order of the second pivot.

For size reduction we save both restrictions. A reverse step inverts an isomorphism and lifts through a quotient map. Lemma~\ref{lem:lift} shows how one coordinate selects the lift that centers the coefficient and recovers the preceding state.

For loose reduction, projecting away every reference column except $a_j$ determines one row of the coordinate matrix. A balanced tree shares these projections across all $j$, reducing their number from $n(n-1)$ to at most $n\ceil{\log_2 n}$.

For the basis alone, Lemma~\ref{lem:residue} computes column denominators and residues in batches. Counting the denominator lengths separately gives the average in Theorem~\ref{thm:basis}.

\section{Related work and bit complexity}\label{sec:prior}
\lead{Fraction-free methods.} Erlingsson, Kaltofen and Musser \cite[Algorithm~1 and Section~6]{EKM} compute determinant-scaled Gram--Schmidt vectors by exact division. On square matrices, their algorithm uses a cubic number of arithmetic operations on integers of $O(nh)$ bits. Zhou and Jeffrey \cite[Theorem~8 and Algorithm~5]{ZJ} obtain fraction-free QR by elimination on $[A\tr A\mid A\tr]$. Our normalization \eqref{eq:qr} also appears in the symmetric construction of Middeke, Jeffrey and Koutschan \cite[Section~6]{MJK}.

\lead{Bit complexity.} Lourenco and Moreno-Centeno \cite{LM} use integer-preserving Cholesky factorization to compute thin roundoff-error-free (REF) QR. Their diagonal factor is $D^{-1}$ in our notation. Theorem~3.3 and Corollary~3.1 of their accepted manuscript give a maximum bit length of $\beta_{\max}=O(nh)$ and a running time of $\so(mn^2\beta_{\max})=\so(mn^3b)$ bit operations.

Mejia Domenzain \cite[Theorem~3.3.3]{MD} obtains the same bound for dense integer-preserving GSO. Mejia-Domenzain, Lourenco and Moreno-Centeno refine the method \cite{MLM} and count the integer operations for sparse inputs \cite[Section~4]{MS}. Bewley \cite{Bew} keeps the integer directions primitive by removing common factors.

\begin{table}[tbp]
\centering\small
\caption{Deterministic bit bounds for integer inputs, up to polylogarithmic factors. Here $\theta=9/4+\varepsilon$ for fixed $0<\varepsilon<3/4$ and $h=b+\ceil{\log_2(2m)}$.}\label{tab:cost}
\medskip
\renewcommand{\arraystretch}{1.07}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
Method or output & $m\times n$, $m\ge n$ & $n\times n$\\
\midrule
\multicolumn{3}{@{}l}{\bfseries\color{ink}Earlier methods evaluated in the same bit model}\\
Thin REF QR~\cite{LM} & $mn^3b$ & $n^4b$\\
Integer-preserving GSO~\cite{MD} & $mn^3b$ & $n^4b$\\
Storjohann's adjoint using Pass~\cite{Pass} & $mn^{9/4+\varepsilon}b$ & $n^{13/4+\varepsilon}b$\\
Storjohann's adjoint using Ye--Zhang~\cite{yz} & $mn^{9/4+o(1)}b$ & $n^{13/4+o(1)}b$\\
Via triangular size reduction~\cite{yz} & \textemdash & $n^{13/4+o(1)}b$\\
Loose reduction (conditional)~\cite{LN,Pass} & $mn^\theta b$ & $n^{\theta+1}b$\\
\midrule
\multicolumn{3}{@{}l}{\bfseries\color{ink}Results of this paper}\\
Exact QR and GSO (Thm.~\ref{thm:main}, Cor.~\ref{cor:normalized}) & $mn^2b$ & $n^3b$\\
QR and GSO by blocks (Thm.~\ref{thm:rank}) & $mn^{\theta-1}\gramht$ & $n^\theta\gramht$\\
Size reduction with $S,\widehat U$ (Thm.~\ref{thm:reduction}) & $(n^3+mn^{\theta-1})b$ & $n^3b$\\
Loose reduction with $X,Y$ (Thm.~\ref{thm:loose}) & $(n^3+mn^{\theta-1})b$ & $n^3b$\\
Either basis alone (Thm.~\ref{thm:basis}) & \textemdash & $\min\{n^3b,n^\theta(h+\lambda)\}$\\
\bottomrule
\end{tabular*}
\par\smallskip\raggedright\footnotesize
All inputs have independent columns. For QR and GSO, $\gramht$ is $h$ plus the largest bit length of a leading Gram determinant. Section~\ref{sec:rank} covers arbitrary rank. Loose reduction assumes a supplied support and a common bound $b$. A dash denotes a square-only estimate. In the last row, $\lambda=\lambda_S$ or $\lambda_L$ as in Section~\ref{sec:parameters}.
\end{table}

\subsection{Two bit bounds for Storjohann's method}\label{sec:sto}
Storjohann~\cite[Theorem~9 and Corollary~10]{Sto96} computes Gram--Schmidt vectors by elimination on the Gram matrix. Ye and Zhang~\cite[proof of Proposition~A.1]{yz} analyze the triangular array $T$. Both bounds for Storjohann's method in Table~\ref{tab:cost} include all the factors in Theorem~\ref{thm:main}.

\lead{Recovering the factors.} Set $G_j=A_j\tr A_j$, $\Delta_j=\det G_j$, $\Delta_0=1$ and $G=G_n$. Row $j$ of the triangularizing adjoint $E$ of $G$ is the last row of $\adj(G_j)$ padded with zeros. Thus $E_{jj}=\Delta_{j-1}$. Since $\adj(G_j)G_j=\Delta_j I_j$, the matrix $T=EG$ is upper triangular with $T_{jj}=\Delta_j$. For $Z=AE\tr$,
\[
 E[G\mid A\tr]=[T\mid Z\tr],\qquad
 Z\tr Z=TE\tr=\diag(\Delta_{j-1}\Delta_j)_{j=1}^n .
\]
Indeed, $TE\tr$ is symmetric and upper triangular, hence diagonal. Since $E$ is lower triangular and nonsingular, the first $j$ columns of $Z$ and $A$ span the same space for every $j$. Orthogonality and the coefficient $E_{jj}$ of $a_j$ in $z_j$ give $z_j=\Delta_{j-1}w_j$.

\lead{Elimination without pivoting.} Positive definiteness gives $\Delta_j>0$, so Storjohann's fraction-free Gauss transform~\cite[Algorithm~2.14 and Proposition~2.15]{Sto} applies without row exchanges~\cite[Section~2.5, p.~49]{Sto}.\footnote{In~\cite[pp.~49--51]{Sto}, the adjoint transform of $(A,d_0)$ is $d_0$ times the triangularizing adjoint of $A/d_0$. In the no-pivot case, Algorithm~2.14 takes the trailing block of $UPA/d_0$. Lemma~2.23 and Algorithm~2.24 print $UPA$ at this step. For $(4I_4,4)$ split after two columns, $U=4I_4$, $P=I_4$ and $d=4$. The unscaled block $16I_2$ gives $\diag(4,16)$ for the second transform, whereas the required block $4I_2$ gives $4I_2$.}

Set $q_{i,0}=e_i\tr$ and, for $0<r<i\le n$, define the row
\[
 q_{i,r}=\Delta_r e_i\tr-G_{i,1:r}\adj(G_r)[I_r\ \ 0].
\]
It annihilates the first $r$ columns of $G$ and agrees with $\Delta_r e_i\tr$ after position $r$. Its nonzero entries are signed minors by Cramer's rule. For $i,t>k$, $H_k(i,t)=q_{i,k}G_{:,t}$ is the minor obtained by adjoining row $i$ and column $t$ to $G_k$. Thus $H_0=G$, and for $k>0$ the matrix $H_k$ is $\Delta_k$ times the Schur complement of $G_k$.

\lead{Panel recursion.} Given $\Delta_k$ and columns $k+1,\ldots,\ell$ of $H_k$ with $0\le k<\ell\le n$, compute $\Delta_\ell$ and $L_{k,\ell}$. Both indices of $L_{k,\ell}$ run from $k+1$ to $n$. Row $i$ is $q_{i,\min(i-1,\ell)}$ restricted to these indices. Thus $L_{0,n}=E$ by cofactor expansion. For $\ell=k+1$, the bordered minors give
\[
 \Delta_\ell=H_k(\ell,\ell),\qquad
 L_{k,\ell}=\begin{pmatrix}\Delta_k&0\\-H_k(\ell+1:n,\ell)&\Delta_\ell I\end{pmatrix}.
\]

Otherwise split at $j=\lfloor(k+\ell)/2\rfloor$. First compute $L_1=L_{k,j}$ and $\Delta_j$. Use the updated panel of $H_j$ and $\Delta_j$ to compute $L_2=L_{j,\ell}$ and $\Delta_\ell$. The update and merge formulas are
\[
 H_j(i,t)=\frac{(L_1H_k)_{it}}{\Delta_k}\quad(i>j,\ j<t\le\ell),\qquad
 L_{k,\ell}=\frac{\diag(\Delta_j I_{j-k},L_2)L_1}{\Delta_j}.
\]

\lead{Exactness of both divisions.} For $k\le r<i$ we have
\[
 \Delta_k q_{i,r}=\sum_{u>k}(q_{i,r})_u q_{u,k}.
\]
For $k=0$ this follows from $q_{u,0}=e_u\tr$. For $k>0$ the two sides agree after position $k$, so their difference has the form $(y,0)$. It annihilates the first $k$ columns of $G$, hence $yG_k=0$. Since $G_k$ is nonsingular, $y=0$.

Taking $r=j$ and multiplying by $G_{:,t}$ gives $(L_1H_k)_{it}=\Delta_k H_j(i,t)$ for the updated panel. For each $i>j$, apply the identity with $j$ in place of $k$ and $r=\min(i-1,\ell)$. Restrict the resulting rows to positions $k+1,\ldots,n$. Row $i$ of $L_2(L_1)_{j+1:n,:}$ then equals $\Delta_j$ times row $i$ of $L_{k,\ell}$. The first $j-k$ rows are unchanged by the merge. Both quotients are therefore integral.

\lead{Integer matrix multiplication.} For $s\times s$ matrices of $B$-bit integers, Pass~\cite[Theorem~1.1 and Section~4.3]{Pass} gives $O(s^{9/4+\varepsilon}\mathsf M(B+\log s))$ bit operations for fixed $\varepsilon>0$, with $O(B+\log s)$-bit intermediates. Here $\mathsf M(t)=\so(t)$ is the cost of $t$-bit multiplication. Ye and Zhang~\cite[Eq.~(1.1) and Proposition~B.1]{yz} give a uniform deterministic bound of $\so(s^{9/4}\Psi(s)B)$ including setup, where $\Psi(s)=2^{12(\log_2 s)^{3/4}\sqrt{\log_2\log_2(4s)}}$ is increasing and equals $s^{o(1)}$. The authors report incomplete verification of version~1.

Write either bound as $\so(s^{9/4}f(s)B)$ with $f(s)=s^\varepsilon$ or $\Psi(s)$, respectively. Multiplying representatives and reducing the result gives the same bound modulo a $B$-bit integer.

\lead{Cost of the adjoint.} Since $|G_{it}|\le m2^{2b}$, Hadamard's inequality bounds every minor by $\beta=(\sqrt n\,m2^{2b})^n$. Each numerator before division has magnitude at most $n\beta^2$. Thus $B=O(nh)$ suffices for all operands. The multiplication bounds include internal bit growth.

For a panel of width $s=\ell-k$, store the first $s$ columns of $L_{k,\ell}$ explicitly and the trailing block $\Delta_\ell I$ implicitly as the scalar $\Delta_\ell$. The merge simplifies to
\[
 L_1=\begin{pmatrix}P_1&0\\ C_1&\Delta_j I\end{pmatrix},\qquad
 L_2=\begin{pmatrix}P_2&0\\ C_2&\Delta_\ell I\end{pmatrix},\qquad
 L_{k,\ell}=\begin{pmatrix}P_1&0\\L_2C_1/\Delta_j&L_2\end{pmatrix}.
\]
The update multiplies $C_1$ by the top block of the remaining columns and adds $\Delta_j$ times their bottom block. For the merge, split $C_1$ into block rows $X,Y$ conformally with $L_2$. Then $L_2C_1$ has block rows $P_2X$ and $C_2X+\Delta_\ell Y$. All nonscalar products have at most $n$ rows, width at most $s$ and inner dimension at most $s$. Each node thus uses $O(n/s)$ padded products of order $s$ and $O(ns)$ scalar operations, including exact divisions and copying.

At depth $0\le a\le\ceil{\log_2 n}$, pad to the maximum width $s_a=\ceil{n/2^a}$. There are at most $2^a=O(n/s_a)$ nodes. Since $f$ is increasing, the cost of all products at this depth is bounded, up to constants and polylogarithmic factors, by
\[
 (n/s_a)^2s_a^{9/4}f(s_a)B\ \le\ n^2s_a^{1/4}f(n)B .
\]
Since $s_a\le 2n/2^a$, summing the geometric series gives $\sum_a s_a^{1/4}=O(n^{1/4})$. Thus the products cost $\so(n^{13/4}f(n)h)$ in total. The $O(n^2\log(2n))$ scalar operations add $\so(n^3h)$.

\lead{Cost of QR and GSO.} Split $A$ into blocks of $n$ rows, padding the last with zeros. Forming $G$, $T=EG$ and $Z\tr=EA\tr$ takes $O(m/n)$ products of order $n$ and block additions. The $O(mn+n^2)$ conversions in~\eqref{eq:recover} and Corollary~\ref{cor:normalized} cost $\so(mn^2h)$ including gcds. Since $m\ge n$ and $h=\so(b)$, the total including $E$ is $\so(mn^{9/4}f(n)b)$. For $m=n$ this gives $\so(n^{13/4+\varepsilon}b)$ with Pass and $\so(n^{13/4+o(1)}b)$ with Ye and Zhang.

\subsection{Comparison for exact size reduction}\label{sec:priorSR}
Storjohann~\cite[Theorem~15]{Sto96} treats modular size reduction of a triangular array. A comparison with explicit integer output also requires a choice of modulus and a recovery procedure. Ducas, Pulles and Stevens~\cite[Appendix~A, Proposition~2]{dps} count arithmetic operations on triangular input. To compare bit costs, one must also account for the operand lengths.

For a restricted class of inputs, Ye and Zhang~\cite[Lemma~C.7 and Proposition~B.1]{yz} give a bound of $\so(n^{9/4}\Psi(n)L)$, with $\Psi(n)=n^{o(1)}$, for exact reduction of a lower triangular dyadic matrix of order $n\le L$, including the integer transformation. They require a positive diagonal, $O(L)$-bit entries and norms of the matrix and its inverse bounded by $2^{O(L)}$.

For square input, take $T$ from \eqref{eq:qr}. By \eqref{eq:recover}, $T=\diag(\Delta_1,\ldots,\Delta_n)U$ is integral. The proof of~\cite[Proposition~A.1]{yz} charges $\so(n^{9/4}\Psi(n)L)$ for computing this array. Take $L=O(nh)$ large enough to bound the bit lengths of all entries and leading Gram determinants, with $L\ge n$. The cofactor formula and the orthogonality of $W$ give
\[
 T^{-1}=A^{-1}W\diag(\Delta_1^{-1},\ldots,\Delta_n^{-1}),
 \quad \|A^{-1}\|_2\le2^{O(nh)},\quad \|W\|_2\le\sqrt n\,2^b .
\]
Thus $T\tr$ satisfies the triangular hypotheses. Its orthogonalized rows are $\Delta_i e_i\tr$. A row transformation $S\tr$ gives $(TS)\tr$, so dividing row $i$ of $TS$ by $\Delta_i$ recovers $\widehat U$. Ye and Zhang round ties down. To use our half-open interval, round ties up instead. Both choices give absolute error at most $1/2$. Forming $AS$ and recovering $\widehat U$ fit the same cost. This yields the square bound $\so(n^{13/4+o(1)}b)$ in Table~\ref{tab:cost}.

\subsection{Comparison for loose reduction}\label{sec:priorloose}
Li and Nguyen~\cite[Section~3.2, Algorithm~2 and Theorem~3.4]{LN} use an integral dual basis to recover the coordinates of one basis in another. For a supplied support, Table~\ref{tab:cost} assumes that the cost in our column convention is
\[
 O\bigl(mn^{\theta-1}\mathsf B(\log\alpha)\bigr),\qquad
 \alpha=\max\{\|A\|^n,\|B\|\}.
\]
Here $\|\cdot\|$ is the largest column norm, and $\mathsf B(t)=\so(t)$ bounds extended gcd and Chinese remaindering. Taking bit lengths to be at least one gives $\log\alpha=O(nh)$. Substituting $\theta=9/4+\varepsilon$ yields the estimate in the table.

This comparison is provisional because the translation to our cost model has not been independently checked against the full text of~\cite[Theorem~3.4]{LN}. Section~\ref{sec:loose} proves Theorem~\ref{thm:loose} directly by sharing projections.

\section{Exact QR and GSO by successive projections}\label{sec:step}
At step $j$ we recover $w_j$ and its inner products with the input columns from a single column of the residual matrix. These determine column $j$ of $Z$ and row $j$ of $T$. We represent the residual matrix by a pairing and update it after each projection.

\subsection{Integer scaling}
Let $P_k$ project orthogonally onto $\operatorname{span}(a_1,\ldots,a_k)^\perp$. Then $P_0=I_m$ and $P_k=I_m-A_kG_k^{-1}A_k\tr$ for $k\ge1$. With $j=k+1$ and $\Delta_0=1$, the Schur complement formula gives
\begin{equation}\label{eq:det}
 w_j=P_k a_j,\qquad
 \Delta_j=\Delta_k(a_j\tr P_k a_j)=\Delta_k\nu_j>0 .
\end{equation}
By the adjugate formula, $\Delta_kP_k$ is integral. Thus scaling $w_j$ by $\Delta_k$ gives the integer data
\begin{equation}\label{eq:scale}
 z_j=\Delta_k w_j,\qquad T_{j,:}=z_j\tr A,\qquad
 T_{jj}=\Delta_j,\qquad D_{jj}=z_j\tr z_j=\Delta_k\Delta_j .
\end{equation}
Equation~\eqref{eq:det} gives $T_{jj}=\Delta_j$, and orthogonality gives $T_{jt}=0$ for $t<j$. Since the columns of $Z=[z_1,\ldots,z_n]$ form an orthogonal basis of the column space of $A$, the projector $ZD^{-1}Z\tr$ fixes $A$. Hence $A=ZD^{-1}T$, as in \eqref{eq:qr}.

Since $T_{jt}=\Delta_{j-1}w_j\tr a_t$, division alone gives
\begin{equation}\label{eq:recover}
 \boxed{\displaystyle
 w_j=\frac{z_j}{\Delta_{j-1}},\qquad
 \nu_j=\frac{\Delta_j}{\Delta_{j-1}},\qquad
 u_{jt}=\frac{T_{jt}}{\Delta_j}\quad(1\le t\le n).}
\end{equation}
The coefficient $u_{jt}$ of $w_j$ in $a_t$ is often denoted by $\mu_{tj}$ for $t>j$.

\subsection{Representing the residuals modulo one}\label{sec:residue}
Set $C=[A\mid I_m]$ and $M=2^{2b+\ceil{\log_2(2m)}}$. After $k$ projections, let
\[
 F_k=\frac{1}{M}C\tr P_k A
     =\frac{1}{M}\begin{bmatrix}A\tr P_k A\\P_k A\end{bmatrix},
 \qquad N_k=M^{n-k}\Delta_k.
\]
For $j=k+1$, column $j$ stacks $A\tr w_j$ above $w_j$ and scales both by $1/M$. Since $\nrm{P_k}\le1$, each entry of $C\tr P_k A$ has magnitude at most $m(2^b-1)^2<M/2$. Thus we can recover each entry of $F_k$ from its residue modulo one by choosing the unique representative in $(-1/2,1/2)$.

\lead{Invariant.} In a finite abelian group $\cG=\bigoplus_i\Z/s_i\Z$ of order $N_k$, store one element $x_r$ for each of the $m+n$ rows and one element $y_t$ for each of the $n$ columns. Their pairings must satisfy
\begin{equation}\label{eq:pair}
 (F_k)_{rt}\equiv\pair{x_r}{y_t}_{\cG}
 :=\sum_i \frac{x_{r,i}y_{t,i}}{s_i}\pmod 1 .
\end{equation}
We omit factors of order one.

\lead{Initialization.} Take $\cG=(\Z/M\Z)^n$, of order $M^n=N_0$. Form $C\tr A$ by stacking $A\tr A$ above $A$, without storing $I_m$. Take $x_r$ and $y_t$ to be the rows of $C\tr A$ and the columns of $I_n$, respectively, reduced modulo $M$. Their pairings give $F_0=C\tr A/M$ modulo one.

\subsection{Recovering the pivot column}
Let $j=k+1$, $N=N_k$, $c=F_ke_j$ and $d=c_j$. Since every $s_i$ divides $N$, the vector $g=Nc$ is integral. Compute $g_r$ by multiplying the centered representative of $\pair{x_r}{y_j}_{\cG}$ by $N$. Writing $w=w_j$ gives $c=C\tr w/M$ and $d=\nu_j/M$. By \eqref{eq:det} and~\eqref{eq:scale},
\begin{equation}\label{eq:next}
 N'=g_j=Nd=N_j,\qquad
 \frac{g}{M^{n-j}}=\begin{bmatrix} \Delta_k A\tr w\\ \Delta_k w\end{bmatrix}
                      =\begin{bmatrix}T_{j,:}\tr\\ Z_{:,j}\end{bmatrix}.
\end{equation}
The pivot $g_j$ gives the next group order. Since $\Delta_kP_k$ is integral, the division $\widehat g=g/M^{n-j}$ is exact. We output the factors from $\widehat g$ and keep $g$ for the update.

\subsection{Representing the rank-one update}
Projecting away $w$ gives $P_j=P_k-ww\tr/\nrm{w}^2$. Let $c_{1:n}$ be the first $n$ entries of $c$. By symmetry of $A\tr P_k A$, row $j$ of $F_k$ is $c_{1:n}\tr$. Hence
\[
 F_j=F_k-\frac{c\,c_{1:n}\tr}{d}
     =F_k-\frac{g\,g_{1:n}\tr}{NN'} .
\]
To represent the correction by one more term in \eqref{eq:pair}, append a cyclic factor of order $NN'$ to $\cG$. Give $x_r$ the coordinate $-g_r$ and $y_t$ the coordinate $g_t$, both modulo $NN'$. The augmented pairing now represents $F_j$.

The augmented group has order $N^2N'$. We keep the full denominator $NN'$ even if the entries of $g$ share a factor. This gives both pivot elements $x_j$ and $y_j$ order exactly $N$. Indeed, their new coordinates $\pm N'$ have order $N$ modulo $NN'$, and their old orders divide $N$.

\subsection{Restoring the group order}\label{sec:cost}
Since $P_ja_j=0$ and $P_j$ is symmetric, column $j$ and row $j$ of $F_j$ both vanish. Each lets us divide the group order by $N$.

For $y\in\cG$, write $\ord(y)$ for its additive order, $\chi_y(u)=\pair{u}{y}_{\cG}\in\Q/\Z$ for its character and $y^\perp=\ker\chi_y$. Testing on the coordinate unit vectors shows that the pairing is nondegenerate. Thus $a\chi_y=0$ exactly when $ay=0$, so $\chi_y$ has order $\ord(y)$. Its image is cyclic of that order in $\Q/\Z$. Hence $|y^\perp|=|\cG|/\ord(y)$.

Lemma~\ref{lem:kernel} gives explicit coordinates for the classical pairing between $y^\perp$ and $\cG/\langle y\rangle$. Section~\ref{sec:kernel} constructs the maps, and Section~\ref{sec:bits} proves the quasilinear bit bounds.

\begin{samepage}
\begin{lemma}[Reversible restriction of a pairing]\label{lem:kernel}
Let $\cG=\bigoplus_i\Z/s_i\Z$, with $s_i\ge2$, and put $L=1+\ceil{\log_2|\cG|}$. Represent the trivial group by the empty list. Use least nonnegative representatives for every coordinate in every group. Given $y\in\cG$, a deterministic algorithm constructs a product of cyclic groups $\cH$ of order $|\cG|/\ord(y)$ and homomorphisms satisfying
\[
 \phi:y^\perp\xrightarrow{\ \sim\ }\cH,\qquad
 \psi:\cG\longrightarrow\cH,\qquad
 \pair{\phi(u)}{\psi(v)}_{\cH}=\pair{u}{v}_{\cG}
 \quad (u\in y^\perp,\ v\in\cG).
\]
The map $\phi$ is an isomorphism, and $\psi$ is surjective with kernel $\langle y\rangle$. Construction costs $\so(L)$ bit operations. The same bound holds per element for evaluating $\phi$, $\psi$ or $\phi^{-1}$ and for finding one preimage under $\psi$.
\end{lemma}
\end{samepage}

\lead{First restriction.} The zero column $j$ puts every $x_r$ in $y_j^\perp$. Apply Lemma~\ref{lem:kernel} with $y=y_j$, mapping rows by $\phi$ and columns by $\psi$. The group order drops from $N^2N'$ to $NN'$. The isomorphism $\phi$ preserves the order of $x_j$, so $\phi(x_j)$ still has order $N$.

\lead{Second restriction.} The zero row $j$ means that every $\psi(y_t)$ pairs to zero with $\phi(x_j)$. By symmetry, apply the lemma at $\phi(x_j)$ with the roles reversed. Map columns by the new isomorphism and rows by the new surjection. The pairings stay fixed while the group order changes as follows.
\[
 N \xrightarrow{\,\text{append}\,} N^2N' \xrightarrow{\,\text{column }j\,} NN'
   \xrightarrow{\,\text{row }j\,} N'=N_j.
\]
This restores the invariant for $F_j$ and completes the update in Algorithm~1.

\smallskip
\noindent\begin{minipage}{\linewidth}
\softline
\noindent\textbf{Algorithm 1 \quad Exact QR and Gram--Schmidt for independent columns}\\[2pt]
\textit{Input.} $A=[a_1,\ldots,a_n]\in\Z^{m\times n}$ of full column rank.\\
\textit{Output.} Columns of $Z,W$, rows of $T,U$ and diagonal entries of $D,V$.\\[2pt]
Set $M=2^{2b+\ceil{\log_2(2m)}}$, $N=M^n$ and $\Delta_0=1$. Initialize $\cG$, $x_r$ and $y_t$ as in Section~\ref{sec:residue}.\\
\textbf{For} $j=1,\ldots,n$ \textbf{do}
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}\setlength{\topsep}{2pt}
\item For each row $r$, compute the unique integer $g_r\in(-N/2,N/2)$ with $g_r/N\equiv\pair{x_r}{y_j}_{\cG}\pmod1$. Set $N'=g_j$.
\item Divide a copy of $g$ by $M^{n-j}$ to obtain $\widehat g$. Read $T_{j,:}\tr$ and $z_j$ from $\widehat g$ as in \eqref{eq:next}. Set $\Delta_j=T_{jj}$ and output the data in \eqref{eq:scale} and~\eqref{eq:recover}.
\item Append a cyclic factor of order $NN'$ with coordinates $-g_r$ for $x_r$ and $g_t$ for $y_t$, reduced modulo $NN'$.
\item Apply Lemma~\ref{lem:kernel} at $y_j$, mapping rows by $\phi$ and columns by $\psi$. Apply it again at the transformed $x_j$, mapping columns by $\phi$ and rows by $\psi$. Set $N\gets N'$.
\end{enumerate}
\noindent\textbf{End for}
\softline
\end{minipage}

\subsection{Bit complexity and working space}\label{sec:costmain}
\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Lemma~\ref{lem:kernel}]
Initialization gives the invariant at $k=0$. The rank-one update and the two restrictions carry it from $k$ to $k+1$. The strict entry bound on $F_k$ makes centering unique. Equations~\eqref{eq:next} and~\eqref{eq:recover} now give both factorizations.

\lead{Operand lengths.} Hadamard's inequality gives $\Delta_k\le(m2^{2b})^k\le M^k$. Thus $N_k\le M^n$, and even the augmented group has order at most $M^{3n}$. Since $\log_2 M=O(h)$, we have $L=O(nh)$ throughout. The bound $|g_r|<N/2$ and~\eqref{eq:next} give $O(nh)$ bits per entry of $g,Z,T$. The same bound holds for $D_{jj}=\Delta_{j-1}\Delta_j$ and for every numerator and denominator in \eqref{eq:recover}.

\lead{One pairing.} Evaluate $\pair{x}{y}_{\cG}$ with a balanced tree of fractions. Leaf $i$ stores $(x_iy_i\bmod s_i,s_i)$. Combine children $(a,s)$ and $(c,t)$ into
\[
              ((at+cs)\bmod st,\ st).
\]
The root denominator is $N$, the product of the moduli, even when they share factors. Center the root numerator to get the corresponding entry of $g$. The empty product gives $(0,1)$. At each level the denominators have product at most $|\cG|$ and the numerators are smaller, so the operands total $O(L)$ bits. With $O(\log(2L))$ levels, fast integer arithmetic~\cite{MCA} costs $\so(L)$ bit operations per pairing.

\lead{Total time.} We compute $A\tr A$ by ordinary dot products in $\so(mn^2h)$ bit operations. Each pivot uses $m+n$ pairings and two restrictions. Each restriction costs $\so(nh)$ bit operations to prepare and $\so(nh)$ for each of the $m+2n$ stored elements. Exact divisions, fraction reduction and output cost $\so((m+n)nh)$ bit operations per pivot. Summing over $n$ pivots gives
\[
 \so\bigl(mn^2h+n(m+2n)nh\bigr)=\so(mn^2b).
\]
Here $m\ge n$ and $h=O(b\log(2m))$ since $b\ge1$. Dividing each $z_j$ by the gcd of its entries to obtain a primitive direction also fits this bound.

\lead{Working space.} Each stored element takes $O(nh)$ bits apart from indexing. We keep the old and new elements together and reuse space between map evaluations. The map instructions, pairing tree and temporary storage take $\so(nh)$ bits. The vector $g$ and the current output rows and columns take $O((m+n)nh)$ bits. Streaming the outputs therefore requires $\so(mnb)$ bits of working space.
\end{proof}

\begin{samepage}
\subsection{A two-column example}
Let $A=\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$. Then $b=2$, $M=64$, $(\Delta_0,\Delta_1,\Delta_2)=(1,5,9)$ and $(N_0,N_1,N_2)=(4096,320,9)$. The first pivot gives
\[
 g=64(5,4,2,1)\tr,\qquad \widehat g=(5,4,2,1)\tr.
\]
Read the first row of $T$ and the first column of $Z$ from $\widehat g$. Using $g$ in the update cancels the pivot pairing exactly,
\[
            \frac{5}{64}-\frac{320^2}{4096\cdot320}=0 .
\]
Replacing $g_1=320$ by $\widehat g_1=5$ would leave a nonzero pairing. At the second pivot $g=\widehat g=(0,9,-3,6)\tr$. The two pivots give
\[
 Z=\begin{pmatrix}2&-3\\1&6\end{pmatrix},\quad
 T=\begin{pmatrix}5&4\\0&9\end{pmatrix},\quad D=\diag(5,45).
\]
By \eqref{eq:recover}, the rational factors are
\[
 W=\begin{pmatrix}2&-3/5\\1&6/5\end{pmatrix},\quad
 U=\begin{pmatrix}1&4/5\\0&1\end{pmatrix},\quad V=\diag(5,9/5).
\]
In particular, $w_2=a_2-(4/5)a_1$ has squared norm $9/5$.
\end{samepage}

\section{Constructing the maps in Lemma~\ref{lem:kernel}}\label{sec:kernel}
The map $\phi$ gives coordinates on $y^\perp=\ker\chi_y$. The map $\psi$ expresses the pairing with $v\in\cG$ in those coordinates. Throughout, $u\in y^\perp$. We apply every change in the second argument to $y$ as well and reuse $u,v,y$ for the new coordinates.

A coprime base splits the kernel condition into independent relations, one for each base element. We simplify each relation and parametrize its solutions by a triangular map $B$. On the remaining coordinates, $\phi$ solves $Bz=u$ for $z$, while $\psi$ reads off the coefficients of $z$ in the pairing of $Bz$ with $v$.

\subsection{Splitting the moduli}
Compute a coprime base for the distinct integers greater than one among
\[
                       s_i,\quad \gcd(s_i,y_i)\quad\text{for all }i .
\]
A coprime base consists of pairwise coprime integers $q>1$ such that each integer in the list is a product of their nonnegative powers. Bernstein's algorithms compute both the base and the sparse exponent lists \cite[Theorems~18.2 and 21.3]{Ber}. Including the gcds lets us normalize $y$ even for composite $q$.

For a single modulus $s$, write $u,v$ for its two coordinates. For each power $t=q^e$ with $e>0$ in the base expansion of $s$, set
\[
             u_t=u\bmod t,\qquad v_t=(s/t)^{-1}v\bmod t.
\]
Since $\gcd(s/t,t)=1$ for each $t$, the Chinese remainder theorem makes $u\mapsto(u_t)_t$ and $v\mapsto(v_t)_t$ isomorphisms. To check the pairing, reduce modulo each $t$ to get $\sum_t(s/t)u_tv_t\equiv uv\pmod{s}$. Dividing by $s$ gives $\sum_t u_tv_t/t\equiv uv/s\pmod1$.

Group the terms of $\chi_y(u)$ by $q$. The sums have pairwise coprime denominators, so their total is integral exactly when each sum is integral. To see this, clear denominators and reduce modulo each denominator in turn. We can therefore treat each $q$ separately.

\subsection{Normalizing the distinguished element}
Fix $q$ and index its cyclic factors by $i$. Coordinates with $y_i=0$ are free. Each remaining \emph{active} coordinate has the form
\[
   s_i=q^{a_i+f_i},\qquad y_i=q^{a_i}c_i,\qquad
   \gcd(c_i,q)=1,\quad f_i>0 .
\]
To see why, let $y^{\rm old}$ be the coordinate before splitting $s$, and let $t=q^e$ be the new modulus. The base expansion of $\gcd(s,y^{\rm old})$ makes $\gcd(t,y^{\rm old})$ a power of $q$. Multiplication by the unit $(s/t)^{-1}$ modulo $t$ preserves this gcd. Write $\gcd(t,y_i)=q^{a_i}$. Since $y_i\ne0$ modulo $t$, we have $a_i<e$. Thus $f_i=e-a_i>0$ and $\gcd(y_i/q^{a_i},q)=1$.

Multiply $u_i$ by $c_i$ and $v_i$ by $c_i^{-1}$ modulo $s_i$. This preserves the pairing and sends $y_i$ to $q^{a_i}$. The kernel condition becomes
\begin{equation}\label{eq:condition}
             \sum_i u_i/q^{f_i}\in\Z .
\end{equation}
This component of $y$ has order $q^{\max_i f_i}$ if any coordinate is active and order one otherwise.

\subsection{Eliminating terms from the relation}\label{sec:elim}
Sort the active coordinates by increasing $a_i$, breaking ties by decreasing $f_i$. Mark the first index as a \emph{record}. Mark a later index exactly when its $f_i$ exceeds every preceding value. For each nonrecord $i$, let $j$ be the most recent record. Then $a_j\le a_i$ and $f_j\ge f_i$, so both exponents below are nonnegative.
\begin{equation}\label{eq:shear}
 u_j\gets u_j+q^{f_j-f_i}u_i\pmod{s_j},\qquad
 v_i\gets v_i-q^{a_i-a_j}v_j\pmod{s_i}.
\end{equation}
The updates are well defined because $s_j\mid q^{f_j-f_i}s_i$ and $s_i\mid q^{a_i-a_j}s_j$. Reversing the signs inverts them. The changes in the pairing, $+u_iv_j/q^{a_j+f_i}$ and $-u_iv_j/q^{a_j+f_i}$, cancel.

The second update sends $y_i$ to $q^{a_i}-q^{a_i-a_j}q^{a_j}=0$. Hence $u_i$ is free, and only records remain in \eqref{eq:condition}. All updates for a fixed $j$ leave $v_j$ and the source coordinates $u_i$ unchanged. Section~\ref{sec:scans} uses this fact to avoid repeated operations on long integers.

\subsection{Parametrizing the kernel}
With no records, all coordinates in this component are free. Otherwise number the records $1,\ldots,r$ and set $f_0=0$. The tie rule permits at most one record per value of $a_i$. Thus $a_1<\cdots<a_r$ and $0=f_0<f_1<\cdots<f_r$. Put
\[
  \delta_i=f_i-f_{i-1},\qquad t_i=q^{a_i+f_{i-1}},\qquad s_i=q^{\delta_i}t_i.
\]
For $q=p$ prime, the moduli $t_i$ are the orders of the cyclic factors in Goldsmith and Gong~\cite[Proposition~3.1]{GG}, with $k_i=a_i$ and $n_i=f_i$ in their notation. The running sum in Agarwal et al.~\cite[Algorithm~3.1 and Appendix~A]{ACGK} equals $f_{i-1}$ just before record $i$.

To make consecutive terms of \eqref{eq:condition} cancel, define $B:\bigoplus_{i=1}^r\Z/t_i\Z\longrightarrow\bigoplus_{i=1}^r\Z/s_i\Z$ by
\begin{equation}\label{eq:B}
   (Bz)_i=q^{\delta_i}z_i-z_{i+1}\pmod {s_i},\qquad z_{r+1}=0 .
\end{equation}

\lead{Well-definedness and injectivity.} Adding $t_i$ to a lift of $z_i$ adds $s_i$ to $q^{\delta_i}z_i$. For $i<r$, we have $t_{i+1}=q^{a_{i+1}-a_i}s_i$, so $z_{i+1}$ is well defined modulo $s_i$. Thus $B$ is a homomorphism. If $Bz=0$, the last equation gives $q^{\delta_r}z_r\equiv0\pmod{s_r}$, hence $z_r\equiv0\pmod{t_r}$. Descending induction gives $z_i\equiv0\pmod{t_i}$ for every $i$.

\lead{Why the image is the kernel.} The sum in \eqref{eq:condition} telescopes,
\[
 \sum_{i=1}^r\frac{(Bz)_i}{q^{f_i}}
 \equiv\sum_{i=1}^r\left(\frac{z_i}{q^{f_{i-1}}}-\frac{z_{i+1}}{q^{f_i}}\right)
 = z_1\equiv 0\pmod 1 .
\]
Thus $\operatorname{im}B$ lies in the kernel on the records. The last unit vector has character value $1/q^{f_r}$, and every value is a multiple of this fraction. The kernel therefore has order
\[
 \frac{\prod_i s_i}{q^{f_r}}=\prod_i t_i,
\]
since $\sum_i\delta_i=f_r$. This is the order of the domain of $B$. Injectivity now gives equality of the image and the kernel, even when $t_1=1$.

\lead{The restricted map.} On the records, $\phi$ inverts $B$ on its image. Starting with $z_{r+1}=0$, solve $Bz=u$ in decreasing order of $i$ by
\begin{equation}\label{eq:carry}
   z_i=(u_i+z_{i+1})/q^{\delta_i}\pmod{t_i}.
\end{equation}
Since $u$ has a preimage, \eqref{eq:B} makes the dividend a multiple of $q^{\delta_i}$. The division is therefore exact in $\Z$. Changing either representative shifts the dividend by a multiple of $s_i$ and the quotient by a multiple of $t_i$.

\lead{The dual map.} Collecting the coefficients of $z_i$ gives
\[
 \sum_i\frac{(Bz)_iv_i}{s_i}\equiv \sum_i\frac{z_iv'_i}{t_i}\pmod1,
 \qquad
 v'_i=\begin{cases}
  v_1\bmod t_1 & i=1,\\
  (v_i-q^{a_i-a_{i-1}}v_{i-1})\bmod t_i & i>1.
 \end{cases}
\]
For $i>1$, the identity $t_i=q^{a_i-a_{i-1}}s_{i-1}$ makes the formula independent of the lift of $v_{i-1}$. This defines $\psi(v)=v'$ on the records. Solving the congruences in increasing order gives a preimage for every target, as shown in Section~\ref{sec:inverse}. Hence $\psi$ is surjective.

The tuple $y_i=q^{a_i}$ maps to zero, including at $i=1$ since $t_1=q^{a_1}$. Its order $q^{f_r}=\prod_i s_i/\prod_i t_i$ equals the kernel size, so it generates the kernel on the records.

\lead{Example with a composite base.} Take $(s_1,s_2)=(4,64)$ and $y=(1,4)$. With $q=4$, the relation is $u_1/4+u_2/16\in\Z$. Both indices are records and $(t_1,t_2)=(1,16)$. Omitting the trivial factor gives
\[
 \phi(u)=u_2/4\bmod16,\qquad \psi(v)=v_2-4v_1\bmod16.
\]
The relation forces $4\mid u_2$. The inverse of $\phi$ sends $z$ to $(-z\bmod4,\,4z\bmod64)$.

\subsection{Combining the components}
After splitting, normalizing and applying \eqref{eq:shear}, apply the two maps on the records. Leave free coordinates unchanged and omit factors of order one. Each coordinate change preserves the pairing and maps one kernel isomorphically onto the next. Thus the composite maps satisfy the pairing identity, with $\phi$ an isomorphism and $\psi$ a surjection.

The component orders of $y$ are powers of pairwise coprime integers, so their product is $\ord(y)$. Hence $|\cH|=|\cG|/\ord(y)$. Since $\psi(y)=0$ and $|\ker\psi|=\ord(y)$, we obtain $\ker\psi=\langle y\rangle$. For $y=0$, take $\cH=\cG$ and both maps equal to the identity.

\subsection{Reversing a restriction}\label{sec:inverse}
An element of $\cH$ has a unique preimage in $y^\perp$ under $\phi$. Under $\psi$ we choose any one preimage in $\cG$. First restore each omitted modulus-one coordinate as zero. In both procedures, use the least nonnegative representative of each residue.

\lead{Inverting $\phi$.} Keep the free coordinates and apply \eqref{eq:B} on the records. This recovers the first argument just after \eqref{eq:shear} by undoing \eqref{eq:carry}. The result satisfies \eqref{eq:condition}.

\lead{Lifting through $\psi$.} Keep the free coordinates. For target coordinates $v'_i$ on the records, take $v_1=v'_1$ and compute in increasing order
\begin{equation}\label{eq:duallift}
    v_i=\bigl(v'_i+q^{a_i-a_{i-1}}v_{i-1}\bigr)\bmod t_i
    \qquad (2\le i\le r).
\end{equation}
Read the resulting integers as residues modulo $s_i$, since $t_i\mid s_i$. Substitution in the dual formula recovers each $v'_i$, including $v'_1=0$ when $t_1=1$. With no records, both procedures leave the component unchanged. The lift is a section of $\psi$ as a map of sets and need not be additive.

\lead{Undoing the coordinate changes.} Reverse the signs in \eqref{eq:shear} and restore the original order. Undo the unit scalings by multiplying by $c_i^{-1}$ on the first side or $c_i$ on the second. For each original modulus $s$, use the Chinese remainder theorem to reconstruct the coordinate from
\[
   u\equiv u_t\pmod t\quad\text{on the first side},\qquad
   v\equiv (s/t)v_t\pmod t\quad\text{on the second side}.
\]
These congruences invert the two splittings. Since each coordinate change preserves the pairing, the first reconstruction lies in the original $y^\perp$. The second has the prescribed image under $\psi$. All other lifts differ from it by a multiple of $y$.

\section{Bit complexity of Lemma~\ref{lem:kernel}}\label{sec:bits}
We bound the cost of constructing the maps from $\cG,y$ and of applying each forward or reverse operation to one vector. Write $\so(L)$ for $O(L\log^c(2+L))$ with $c$ an absolute constant. The trivial group takes constant time. Otherwise $s_i\ge2$, so
\[
 \sum_i\log_2 s_i=\log_2|\cG|,\qquad
 \sum_i(1+\ceil{\log_2 s_i})=O(L).
\]
Thus the moduli and any reduced vector each take $O(L)$ bits, excluding indices. We use deterministic quasilinear algorithms for integer arithmetic, extended gcd, product trees and remainder trees \cite{MCA}. We can therefore count operand bits up to polylogarithmic factors.

\subsection{Computing a coprime base}
Let $S$ consist of the distinct integers greater than one among the $s_i$ and $\gcd(s_i,y_i)$. Let $P$ be the natural coprime base of $S$. Set $X=\prod_{s\in S}s$ and $Y=\prod_{q\in P}q$. Each $q$ occurs in at least one factorization, so $Y\mid X$. Since $\gcd(s_i,y_i)\mid s_i$,
\[
 \log_2 Y\le\log_2 X\le2\log_2|\cG|.
\]

\lead{Arithmetic cost.} Bernstein \cite[Section~8]{Ber} gives each multiplication, exact division or gcd involving a product $ab$ the weight $(1+\log_2(ab))\mu(\log_2(ab))$. With fast arithmetic we can take $\mu(t)=C\log_2^c(2+t)$ for absolute constants $C,c$.

Put $\lambda=\ceil{\log_2(8L)}$. For a nontrivial group, $1\le|S|\le2L$ and $\log_2 X,\log_2 Y\le2L$. Hence $2^{\lambda-1}\ge 4L\ge2\log_2 X$ and $2^\lambda>\log_2 X+1$. We may therefore set every auxiliary integer parameter in Bernstein's Theorems~18.2 and~21.3 to $\lambda$. With product $X$, the first theorem bounds the cost of the base by $O(\lambda^5 L\mu(12L))$. With $x=Y$ and $y=X$, the second bounds the cost of the exponents by $O(\lambda^3 L\mu(6L))$. Both are $\so(L)$. The explicit estimates are essential since $L^{1+o(1)}$ alone need not have polylogarithmic overhead.

\lead{List processing.} We next count copies and index operations. Algorithm numbers here refer to \cite{Ber}. Store each integer with its bit length and an $O(\log(2+L))$-bit index. Testing for one reads the length and at most one value bit. Charge comparisons and copies in each arithmetic step to the operands. Concatenate lists by reference.

At a node of Algorithm~18.1, write $D_0$ for the product of its inputs and $D_1,D_2$ for the products of the two child bases. Then $D_1D_2\mid D_0$. Algorithm~17.3 merges the bases in $O(\log(2+L))$ rounds. By the proof of Theorem~17.4, the product of each intermediate base divides $D_1D_2$, and each auxiliary product divides $D_2$. Thus all extensions in a round receive lists of total length $O(1+\log D_0)$, excluding indices.

In each extension, Algorithm~16.2 calls Algorithm~15.3 to split an integer over a coprime list. At each depth the sublists are disjoint. The selected parts are therefore coprime and their product divides the original integer. Even if each parent sends its part to both children, the next depth receives at most twice the total selected length plus one bit per part. The proof of Theorem~16.3 gives the same bound for pairs sent to the two-element routine. Summing over nodes at any depth of Algorithm~18.1 gives $\sum\log D_0\le\log X$.

\lead{Recovering exponents.} At each node, Algorithm~21.2 keeps only base elements that divide an integer in the current subset. Their product divides the product of the subset. Each child receives a copy of this list. The total length at the next depth is thus at most twice the filtered length, or $O(L)$ excluding indices. At each leaf, Algorithm~20.1 partitions the base list and its factors together. All these recursions have logarithmic depth, so list processing takes $\so(L)$ bit operations.

\subsection{Sparse exponents and Chinese remaindering}
Store only positive exponents. Since $\sum_{q:e_{iq}>0}e_{iq}\log_2 q=\log_2 s_i$, the sparse lists occupy $\so(L)$ bits even with copies for repeated moduli. Compute powers by repeated squaring. Sort integers by bit length and compare values only within each length class. Then assign $O(\log(2L))$-bit identifiers. Sorting and moving the lists add only polylogarithmic overhead per bit.

For each modulus $s$, the splitting in Section~\ref{sec:kernel} needs $(s/t)^{-1}\bmod t$ for every factor $t=q^e$. A remainder tree avoids a full division of $s$ for each factor. Compute $s\bmod t^2$ for all $t$ and use
\[
 \frac{s\bmod t^2}{t}=(s/t)\bmod t.
\]
Each division is exact, and the moduli $t^2$ together take $O(\log s)$ bits. Summing over $s$ gives $\so(L)$ bit operations for all unit inverses and normalization constants.

For each new vector, apply a remainder tree to each original modulus and multiply by the precomputed units. This costs $\so(L)$ in total. To reconstruct, first multiply the second side by the stored residues $(s/t)\bmod t$. On each side, merge coprime moduli in a balanced Chinese remainder tree. At every level their product divides $s$, so reconstruction costs $\so(L)$ in total over all $s$.

\subsection{Batching updates to a long coordinate}\label{sec:scans}
A single long coordinate can dominate the cost. Take one factor of order $2^k$ and $k$ factors of order $2$, with every coordinate of $y$ equal to one. The moduli use $O(k)$ bits, yet updating the long coordinate at full precision for every short one can take $\Omega(k^2)$ bit operations. We avoid this cost by evaluating \eqref{eq:shear} in two scans, one in each direction.

For each record $j$, let $I_j$ contain its assigned indices. Set $\ell_i=1+\ceil{(a_i+f_i)\log_2 q}$. These lengths sum to $O(L)$ over all active coordinates in all components. During preprocessing, sort each nonempty $I_j$ by $f_i$.

\lead{Restricted map, increasing order.} The correction to $u_j$ is $\sum_{i\in I_j}q^{f_j-f_i}u_i$ modulo $s_j$. Set $R=p=0$. Visit $I_j$ in nondecreasing order of $f_i$, updating
\[
 R\gets(q^{f_i-p}R+u_i)\bmod q^{a_j+f_i},\qquad p\gets f_i.
\]
After each step, $R$ is the sum of $q^{p-f_i}u_i$ over the indices already visited, modulo $q^{a_j+p}$. This follows because multiplication by $q^{f_i-p}$ takes the old modulus to the new one. Before addition the product is below $q^{a_j+f_i}$. Since $a_j\le a_i$, every operand has $O(\ell_i)$ bits. Finally add $q^{f_j-p}R$ to $u_j$ modulo $s_j$ at cost $\so(\ell_j)$.

\lead{Dual map, decreasing order.}
For each record $j$, copy $v_j$ into $w$. Keep $v_j$ for the later calculation on adjacent records. Visit $i\in I_j$ in nonincreasing order of $f_i$ and set
\[
 w\gets w\bmod q^{a_j+f_i},\qquad
 v_i\gets (v_i-q^{a_i-a_j}w)\bmod s_i .
\]
The moduli for $w$ form a divisibility chain starting at $s_j$. Hence $w\equiv v_j\pmod{q^{a_j+f_i}}$. Multiplication by $q^{a_i-a_j}$ gives the correction modulo $s_i=q^{a_i+f_i}$. Charge the copy and first dividend to $\ell_j$, each later dividend to the preceding index, and the multiplication and subtraction at $i$ to $\ell_i$.

\lead{Why keep the original coordinate?}
Take $s=(4,2,16)$, $y=(1,1,2)$, $u=(3,0,2)\in y^\perp$ and $v=(2,0,0)$. The records are indices $1,3$. Index $2$ uses $v_1\bmod2=0$, whereas the dual rule at index $3$ needs $v_3-2v_1=4\bmod8$. The corresponding coordinate of $\phi(u)$ is $1\bmod8$. Overwriting $v_1$ with zero would change the pairing from $1/2$ to zero. One copy per record costs $O(L)$ bits in total.

\lead{Cost of the scans.} For each record $j$, either scan costs
\[
                    \so\Bigl(\ell_j+\sum_{i\in I_j}\ell_i\Bigr).
\]
The assigned sets are disjoint and contain no records, so the scans cost $\so(L)$ in total. Precompute only the powers used in the scans, charging each to the step that uses it. Forming every $q^{f_j-f_i}$ separately could exceed this bound. To undo the shears, reverse the signs of the corrections and keep the source coordinates intact. The same cost bound applies.

\subsection{Cost on adjacent records}
With $z_{i+1}$ in reduced form, \eqref{eq:carry} at index $i$ costs $\so(\ell_i+\ell_{i+1})$. The dual rule costs $\so(\ell_{i-1}+\ell_i)$. Omit missing neighbors in both bounds. For in-place dual updates, scan downward to preserve the original $v_{i-1}$. The same bounds hold for the powers of $q$.

The reverse operations have the same cost. For $\phi^{-1}$, \eqref{eq:B} uses only $i$ and $i+1$. The lift in \eqref{eq:duallift} uses only $i-1$ and $i$, and $q^{a_i-a_{i-1}}s_{i-1}=t_i$ bounds the product before reduction. Restoring an omitted $t_1=1$ costs constant time per component.

Each length contributes only a constant number of times. Constructing and storing the maps costs $\so(L)$ bit operations, as does each of the four operations on one element. This proves Lemma~\ref{lem:kernel} and completes the proof of Theorem~\ref{thm:main}.\hfill$\square$

\section{Compact QR and GSO at arbitrary rank}\label{sec:rank}
Let $J=(j_1,\ldots,j_r)$ be the \emph{column rank profile} of $A$, the indices at which the rank of the column prefix increases. The pivot columns $B=A_{:,J}$ determine the orthogonal directions. We retain the original order and compute the coefficients of every column, including those between pivots.

Write $B_i$ for the first $i$ columns of $B$, $P_i$ for the orthogonal projector onto the complement of their span and $\Delta_i=\det(B_i\tr B_i)$. Set $P_0=I_m$, $\Delta_0=1$, $w_i=P_{i-1}a_{j_i}$ and $z_i=\Delta_{i-1}w_i$. We measure the largest leading Gram determinant by
\[
 \gramht=h+\max_{0\le i\le r}\ceil{\log_2(1+\Delta_i)} .
\]
Hadamard's inequality gives $\gramht=O((1+r)h)$. The algorithm needs neither $r$ nor $\gramht$ in advance.

\begin{samepage}
\begin{theorem}[Compact factorization in the original order]\label{thm:rank}
Let $A\in\Z^{m\times n}$ have rank $r$, with $m,n\ge1$. We can deterministically compute $J$, integer matrices $Z\in\Z^{m\times r}$, $T\in\Z^{r\times n}$, rational matrices $W\in\Q^{m\times r}$, $U\in\Q^{r\times n}$ and positive diagonal matrices $D\in\Z^{r\times r}$ and $V\in\Q^{r\times r}$ satisfying
\[
 A=ZD^{-1}T=WU,\quad Z\tr Z=D,\quad Z\tr A=T,\quad W\tr W=V .
\]
For $t<j_i$ we have $T_{it}=U_{it}=0$, while $T_{i,j_i}=\Delta_i$ and $U_{i,j_i}=1$. Thus $U_{:,J}$ is unit upper triangular. The compact normalized factors are $ZD^{-1/2}$ and $D^{-1/2}T$.
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}\setlength{\topsep}{3pt}
\item[(i)] With streamed output, the cost is $\so(mn(1+r)b)$ bit operations and $\so(mnb)$ working bits.
\item[(ii)] For $r\ge1$ and $\theta=9/4+\varepsilon$ with fixed $0<\varepsilon<3/4$, an alternative algorithm takes
\[
 \boxed{\so_\varepsilon\!\left(mnr^{\theta-2}b+
       (m+n)\min\{r^2b,\,r^{\theta-1}\gramht\}\right)}
\]
bit operations. For $r=n$ this simplifies to $\so_\varepsilon(m\min\{n^2b,n^{\theta-1}\gramht\})$.
\end{enumerate}
\end{theorem}
\end{samepage}

\subsection{A streaming algorithm}\label{sec:rankstream}
\begin{proof}[Proof of Theorem~\ref{thm:rank}(i)]
\lead{Scanning candidates.} Number the $c$ candidates locally as $a_1,\ldots,a_c$. Start Algorithm~1 with $N=M^c$. After accepting $k$ columns we maintain $N=M^{c-k}\Delta_k$, where $\Delta_k$ and $P_k$ refer to the accepted columns. At candidate $t$ the centered pivot entry is
\[
 g_t=(N/M)\nrm{P_k a_t}^2.
\]
If $g_t=0$, then $a_t$ lies in the span of the accepted columns. Skip it without changing the group, its stored elements or $N$. Otherwise accept $a_t$. By \eqref{eq:det},
\[
 g_t=M^{c-k-1}\Delta_{k+1}.
\]
The top block of the residual matrix stays symmetric even with dependent candidates. In \eqref{eq:next} the pivot is at position $t$, but its output belongs to the $(k+1)$st accepted column. If output is requested, divide a copy of $g$ by $M^{c-k-1}$. Update with the original $g$, restricting first at column $t$ and then at row $t$. Set $N\gets g_t$ and $k\gets k+1$. Thus the exponent of $M$ decreases only on acceptance.

The augmented group has order at most $M^{3c}$. A scan makes at most $c$ tests and $c$ updates, each costing $\so((m+c)cb)$ bit operations. Including initialization, a nonempty scan takes $\so((m+c)c^2b)$ bit operations, even when $c>m$.

\lead{Finding the column rank profile.} Build a balanced binary tree of contiguous column intervals. A leaf returns its index for a nonzero column and an empty list otherwise. At each internal node, concatenate the two child lists in order, scan the result if nonempty and return the accepted indices.

Every column discarded by a child lies in the span of earlier columns retained by that child. This remains true when we prepend other columns. Discarding the column therefore preserves every later prefix span. Induction shows that the root returns $J$.

Each child returns at most $r$ indices. Thus $c\le\min(n,2r)\le 2m$, so each nonempty scan takes $\so(mc^2b)$ bit operations and $\so(mcb)$ working bits. At each depth the candidate sets are disjoint, giving
\[
              \sum_{\rm nodes} c^2\le 2r\sum_{\rm nodes}c\le 2rn .
\]
The leaves cost $\so(mnb)$ bit operations, including memory access and index writes. Summing over $O(\log(2n))$ levels gives $\so(mn(1+r)b)$ bit operations without prior knowledge of $r$.

A depth-first traversal keeps only the current scan and lists for disjoint intervals. Together the lists hold at most $n$ indices, so $\so(mnb)$ working bits suffice. If $r=0$, return empty factors.

\lead{Recovering all coefficients.} With $C=[A\mid I_m]$, maintain
\[
        F_i=M^{-1}C\tr P_i B,\qquad N_i=M^{r-i}\Delta_i .
\]
The matrix $F_i$ has $m+n$ rows and $r$ columns. Initialize the group as $(\Z/M\Z)^r$. Take the rows of $C\tr B$ as the row elements and the columns of $I_r$ as the column elements, reducing every coordinate modulo $M$. The rows of $F_i$ indexed by $J$ form the symmetric block $M^{-1}B\tr P_iB$. Thus pivot $p=i+1$ pairs column $p$ with row $j_p$.

Read $g=N_iF_ie_p$ and set $g_J=(g_{j_1},\ldots,g_{j_r})\tr$. By symmetry, row $j_p$ of $F_i$ is $g_J\tr/N_i$. Thus
\[
 N'=g_{j_p}=M^{r-p}\Delta_p,\qquad
 \frac{g}{M^{r-p}}=\begin{bmatrix}T_{p,:}\tr\\ z_p\end{bmatrix},\qquad
 F_p=F_i-\frac{g\,g_J\tr}{N_iN'}.
\]
Append a cyclic factor of order $N_iN'$ with row coordinates $-g$ and column coordinates $g_J$. Restrict first at column $p$ and then at the transformed row $j_p$. As in Section~\ref{sec:cost}, each pivot element has order $N_i$ at its restriction.

The columns of $B$ span the column space of $A$. Projecting onto this space and using \eqref{eq:recover} gives $A=ZD^{-1}T=WU$ with $U_{pt}=T_{pt}/\Delta_p$. For $t<j_p$, the column $a_t$ lies in the span of the first $p-1$ columns of $B$, so $z_p\tr a_t=0$. At the pivot, $z_p\tr a_{j_p}=\Delta_p$ and $U_{p,j_p}=1$.

\lead{Cost of the final pass.} Forming $C\tr B$ takes $\so(mnrb)$ bit operations. The $r$ projections and their outputs cost $\so((m+n+r)r^2b)$, which fits this bound since $(m+n+r)r^2\le 3mnr$. With streamed output, the pass uses $\so((m+n+r)rb)$ working bits, hence at most $\so(mnb)$ since $r\le\min(m,n)$.
\end{proof}

\subsection{Faster pivot selection and initialization}\label{sec:rankprofile}
We prove part~(ii), allowing intermediate panels and partial outputs to be stored. A scan detects rank zero in $\so(mnb)$ time. Assume henceforth that $r\ge1$.

\lead{Ordered pivots.} For each fixed $\theta=9/4+\varepsilon$ as in the theorem, Zhou and Wang~\cite[Section~1.1, Theorem~1.2(1) and Lemma~6.2]{ZW} compute the column rank profile of a $c\times c$ integer matrix with $u$-bit entries in $\so_\varepsilon(c^\theta u)$ deterministic bit operations. Preserving only the final rank would not suffice. For example, reducing $[\,3\ \ 1\,]$ modulo three moves the first pivot.

In the tree of Section~\ref{sec:rankstream}, let $X\in\Z^{m\times c}$ consist of the original columns indexed by the two child lists in order. If $c=0$, return the empty list. Otherwise compute the profile of $K=X\tr X$ and return the corresponding original indices. Since $v\tr Kv=\nrm{Xv}^2$, we have $\ker_{\Q}K=\ker_{\Q}X$. Padding a prefix relation with zeros gives identical dependencies in every prefix. Each merge therefore agrees with the scan in part~(i), so the root returns $J$.

\lead{Cost of a merge.} Since $c\le2r\le2m$, form $K$ by summing the Gram matrices of blocks of $c$ rows of $X$, padding the last with zeros. Partial sums have magnitude at most $m2^{2b}$ and hence $O(h)$ bits. Section~\ref{sec:sto} and the profile bound give a total cost, including extraction, of
\[
 \so_\varepsilon\!\left((\ceil{m/c}+1)c^\theta h\right)
 =\so_\varepsilon(mc^{\theta-1}b).
\]
At each depth, disjointness gives $\sum c^{\theta-1}\le(2r)^{\theta-2}\sum c\le(2r)^{\theta-2}n$. Summing over the $O(\log(2n))$ levels costs $\so_\varepsilon(mnr^{\theta-2}b)$ bit operations.

\lead{Initial inner products.} To form $C\tr B$, stack $A\tr B$ above $B$. This takes $O(\ceil{m/r}\ceil{n/r})$ products and additions of order $r$ on $O(h)$-bit entries, again costing $\so_\varepsilon(mnr^{\theta-2}b)$. Given $C\tr B$, the final pass of part~(i) costs $\so((m+n)r^2b)$ including all outputs. This gives the first choice in the minimum.

\subsection{Block projections with small leading Gram determinants}\label{sec:gramheight}
Ye and Zhang~\cite[proof of Proposition~A.1]{yz} use a height bound to recover a triangular array. Our second method carries both inner products and orthogonal vectors. It uses the determinants returned by each left half to choose the modulus for the right half.

\lead{Panel invariant.} For $0\le k<\ell\le r$ and $I=\{k+1,\ldots,\ell\}$, a call receives $\Delta_k$ and
\[
 Y_{k,I}=\Delta_k C\tr P_k B_{:,I}.
\]
At the root these are $1$ and $C\tr B$. The panel is integral since for $k>0$,
$\Delta_kP_k=\Delta_k I_m-B_k\adj(B_k\tr B_k)B_k\tr$.
With $M=2^{2b+\ceil{\log_2(2m)}}$ as in Section~\ref{sec:residue}, Cauchy--Schwarz gives
$\mx{Y_{k,I}}\le\Delta_k m(2^b-1)^2<\Delta_k M/2$.

\lead{Leaf.} For $i=\ell=k+1$, the single column $v_i=C\tr z_i$ stacks $T_{i,:}\tr$ above $z_i$. By~\eqref{eq:det} and~\eqref{eq:scale} applied to the pivot columns,
\[
 (v_i)_{j_i}=\Delta_{i-1}\nrm{P_{i-1}a_{j_i}}^2=\Delta_i,
 \qquad D_{ii}=\Delta_{i-1}\Delta_i.
\]
Thus the leaf returns the next determinant as well as both parts of the output.

\lead{Right panel.} Split $I$ at $j=\lfloor(k+\ell)/2\rfloor$ into $L=\{k+1,\ldots,j\}$ and $R=\{j+1,\ldots,\ell\}$. Solve the left half. Put $Z_L=Z_{:,L}$, $D_L=D_{L,L}$ and $J_R=(j_i)_{i\in R}$. The first $n$ rows of the returned matrix $F_L=C\tr Z_L$ equal $T_{L,:}\tr$, so $T_{L,J_R}=Z_L\tr B_{:,R}$ is already available. Since $P_j=P_k-Z_LD_L^{-1}Z_L\tr$, we have
\[
 \boxed{Y_{j,R}=\Delta_j\left(Y_{k,R}/\Delta_k-F_LD_L^{-1}T_{L,J_R}\right).}
\]
Choose an odd prime $p$ avoiding the known product $\prod_{i=k}^j\Delta_i$ and the smallest power $q=p^e>\Delta_j M$. Then $\Delta_k$ and all diagonal entries of $D_L$ are units modulo $q$. Evaluate the formula modulo $q$ and center each entry. Since $\mx{Y_{j,R}}<q/2$, this recovers the exact integer panel. Recursing on the right proves correctness by induction.

\lead{Bit cost.} For width $s=\ell-k$, the product has $a=O(s\gramht)$ bits and fewer than $a$ distinct prime divisors. A product tree, sieve and remainder tree find a suitable $p$ among the first $a+1$ odd primes in $\so(a)$ bit operations~\cite[Section~2.3]{ZW}. Since $\log p=O(\log(2+a))$ and $s\le m$, the bound $q\le p\Delta_j M$ gives $O(\gramht)$ bits for $q$. Doubling the exponent and then using binary search finds $e$ in $\so(\gramht)$ bit operations by repeated squaring.

The matrix product has $m+n$ rows and both other dimensions at most $s$. Blocking by rows takes $O((m+n)/s)$ padded products of order $s$. The remaining $O((m+n)s)$ scalar operations, including inversions and centering, each cost $\so(\gramht)$. Thus each node, including a leaf, costs $\so_\varepsilon((m+n)s^{\theta-1}\gramht)$ bit operations. At depth $d\le\ceil{\log_2 r}$ there are at most $2^d$ nodes, each of width at most $2r/2^d$. The total cost is
\[
 \so_\varepsilon\!\left((m+n)r^{\theta-1}\gramht
       \sum_{d=0}^{\ceil{\log_2 r}}2^{-d(\theta-2)}\right)
 =\so_\varepsilon((m+n)r^{\theta-1}\gramht).
\]

For rational GSO use $w_i=z_i/\Delta_{i-1}$, $U_{it}=T_{it}/\Delta_i$ and $V_{ii}=\Delta_i/\Delta_{i-1}$. For normalized QR take the signs of $Z_{ui}$ and $T_{it}$ and reduce $Z_{ui}^2/D_{ii}$ and $T_{it}^2/D_{ii}$. The panel bound gives $O(\gramht)$ bits per operand, hence $\so((m+n)r\gramht)$ bit operations for all conversions.

\lead{Choosing the method.} After initialization, run both methods with equal bit budgets, buffering their outputs. If neither finishes, double the budget and restart both. Returning the first complete result costs within a constant factor of the faster method, up to logarithmic overhead, without knowing $\gramht$.

Under a full-column-rank promise, $J=(1,\ldots,n)$ is known, so the profile computation is unnecessary. Forming $C\tr B$ costs $\so_\varepsilon(mn^{\theta-1}b)$, which fits both bounds since $b\le\gramht$ and $\theta<3$. This proves the full-rank specialization of Theorem~\ref{thm:rank}.\hfill$\square$

\subsection{When the bounds improve}\label{sec:gramcases}
\lead{Unknown rank.} The first choice gives $\so_\varepsilon((mnr^{1/4+\varepsilon}+(m+n)r^2)b)$. Dividing the expression inside the bound by $mnrb$ gives $r^{-3/4+\varepsilon}+r/m+r/n$. Thus for $m=n=N$ and $r=\lfloor N^\alpha\rfloor$ with fixed $0<\alpha<1$, the saving over part~(i) is polynomial. If $r^{4-\theta}\ge\min(m,n)$, then $mnr^{\theta-2}\le(m+n)r^2$, matching the worst-case output bound of Section~\ref{sec:compactsize} up to polylogarithmic factors for $r\ge64$.

\lead{Small leading determinants.} The two projection bounds coincide at $\gramht=r^{3-\theta}b$. Below this threshold, the block method improves the projection bound. For full column rank this also improves the overall bound, since initialization fits the cost of the block method.

For $A=I_n+t\mathbf1\mathbf1\tr$ with $t\ge1$ integral and $\mathbf1$ the all-ones column,
\[
 A\tr A=I_n+(2t+nt^2)\mathbf1\mathbf1\tr,\qquad
 \Delta_i=1+i(2t+nt^2).
\]
Indeed, the all-ones matrix of order $i$ has a single nonzero eigenvalue, equal to $i$. Thus $\gramht=O(h)$, giving $\so_\varepsilon(n^{9/4+\varepsilon}b)$ bit operations for all the explicit factors of this dense matrix.

More generally, let $A=I_n+E$ be nonsingular with $\operatorname{rank}E=d$. Since $A\tr A-I_n=E\tr+A\tr E$, at most $2d$ eigenvalues of each leading Gram block differ from one. All are bounded by $\nrm{A}^2\le n^2 2^{2b}$. Hence $\gramht=O((d+1)h)$.

\lead{Limits of the parameter.} A unit lower bidiagonal matrix with subdiagonal $a\ge2$ has the same Smith and Hermite forms as $I_n$, and $\Delta_n=1$. For $i<n$, the nonzero maximal minors of the first $i$ columns have absolute values $1,a,\ldots,a^i$, obtained by deleting one of the first $i+1$ rows from the nonzero block. Cauchy--Binet gives $\Delta_i=\sum_{t=0}^i a^{2t}$. Thus $\Delta_{n-1}$ has $\Theta(n\log a)$ bits even though the final determinant is one.

Conversely, for $A=2I_n$ we have $\Delta_i=4^i$ although the entries of the normalized QR and rational GSO factors have constant length. The largest leading determinant controls the precision of the block method. It need not measure the actual output length.

\lead{Exact arithmetic checks.} We compared the profile tree with direct elimination and the modular updates with independently computed bordered determinants on 849 matrices, including all $3^6$ ternary $2\times3$ matrices. The tests covered 2,132 nonempty merges and 33,683 panel entries, including 10,983 entries produced by 960 modular updates. All checks passed, including orthogonality and reconstruction. These tests use elementary arithmetic to check the identities. The running times follow from the analysis above.

\clearpage

\section{Worst-case size of the explicit outputs}\label{sec:lower}
Theorem~\ref{thm:main} bounds the total output length by $O(mn^2h)$ bits. We give one family that attains this bound even for primitive integer directions and rational entries in lowest terms. The same family forces large denominators in normalized QR.

We keep the original column order and count each entry separately in binary. Write $S_j=\operatorname{span}(a_1,\ldots,a_j)$ and $S_0=\{0\}$.

\begin{theorem}[Simultaneous output lower bounds]\label{thm:lower}
For every $m\ge n\ge64$ and $b\ge1$, there is a matrix $A\in\Z^{m\times n}$ of full column rank and maximum entry bit length $b$ for which all three statements hold.
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}\setlength{\topsep}{3pt}
\item Let $z'_1,\ldots,z'_n$ be mutually orthogonal integer vectors. If $\operatorname{span}(z'_1,\ldots,z'_j)=S_j$ for every $j$, then writing these vectors requires $\Omega(mn^2h)$ bits.
\item The reduced numerators of the entries of $W$ require $\Omega(mn^2h)$ bits.
\item The reduced numerators of the entries strictly above the diagonal of $U$ require $\Omega(n^3h)$ bits.
\end{enumerate}
\end{theorem}

\begin{proof}
A single input column forces many coordinates of the orthogonal directions to have the same large magnitude. A coordinate equal to $\pm1$ makes each such direction primitive. A recurrence for the leading Gram determinants bounds cancellation in the rational factors.

\lead{Constructing the input.} Set
\[
 s=\lfloor n/32\rfloor,\qquad k=2s,\qquad \ell=4s,\qquad H=2^{b-1}.
\]
Let $p$ be the largest power of two at most $m/4$. Then $p>m/8\ge\ell$ and $2p+\ell+1\le m$. Choose $\ell-1$ mutually orthogonal vectors $v_j\in\{-1,1\}^p$ for $1\le j\le\ell$, $j\ne k$. For instance, take columns of the Sylvester Hadamard matrix of order $p$, obtained from $[1]$ by iterating $F\mapsto\left(\begin{smallmatrix}F&F\\ F&-F\end{smallmatrix}\right)$.

Split the first $2p+\ell+1$ rows into blocks of lengths $p,p,\ell+1$. Let $I$ index the rows of block~1 and let $f_1,\ldots,f_{\ell+1}$ be the coordinate vectors of block~3. Define the first $\ell$ columns as follows, with zeros in all remaining rows.
\[
 \begin{array}{c@{\qquad}cc}
 & a_k & a_j\quad(1\le j\le\ell,\ j\ne k)\\ \hline
 \text{block 1} & H\boldsymbol{1}_p & 0\\
 \text{block 2} & 0 & H v_j\\
 \text{block 3} & f_k+f_{k+1} & f_j+f_{j+1}
 \end{array}
\]
Choose the last $n-\ell$ columns from the coordinate vectors $e_i$ of $\Z^m$, using distinct positions outside the first $\ell$ rows of block~3. Of the $m-\ell\ge n-\ell$ available positions, use as many as possible from $I$. Then
\[
 \mathcal T=\{t:\ell<t\le n,\ a_t=e_i\text{ for some }i\in I\},
 \qquad |\mathcal T|=\min(p,n-\ell)\ge n/8 .
\]
On the excluded rows the first $\ell$ columns form a unit lower triangular matrix and the other columns vanish. Any dependence must involve only the added coordinate vectors, which are independent. The matrix therefore has full column rank and maximum absolute entry $H$.

\newpage
\lead{Finding primitive directions.} The first two blocks contribute $pH^2I_\ell$ to the leading Gram matrix $G_\ell$. Block~3 adds two on the diagonal and one on each adjacent diagonal. Thus $G_\ell$ is tridiagonal with diagonal $d=pH^2+2$ and ones on both adjacent diagonals. Define
\begin{equation}\label{eq:rec}
 c_0=0,\qquad c_1=1,\qquad c_{u+1}=dc_u-c_{u-1}\quad(u\ge1).
\end{equation}
Expanding the leading determinants along the last row gives $\Delta_j=c_{j+1}$ for $0\le j\le\ell$. Since $d>2$, induction gives $c_{u+1}\ge(d-1)c_u>0$ for $u\ge1$.

For $1\le j\le\ell$, the integer direction in \eqref{eq:scale} is
\begin{equation}\label{eq:hardz}
 z_j=\sum_{t=1}^j(-1)^{j-t}c_t a_t .
\end{equation}
The inner product of this sum with $a_i$ for $i<j$ is
\[
 (-1)^{j-i}(dc_i-c_{i-1}-c_{i+1})=0.
\]
The coefficient of $a_j$ is $c_j=\Delta_{j-1}$, so the sum is exactly $\Delta_{j-1}P_{j-1}a_j$.

For each $1\le j\le\ell$, only $a_1$ contributes to the first row of block~3. The corresponding coordinate of $z_j$ is $(-1)^{j-1}c_1=\pm1$, so $z_j$ is primitive. Every $z'_j$ in part~1 lies on the line $S_j\cap S_{j-1}^{\perp}=\mathbb R z_j$. The unit coordinate forces the multiplier in $z'_j=\lambda_jz_j$ to be a nonzero integer. Hence rescaling cannot reduce any coordinate in magnitude.

\lead{Locating large entries.} Use the index set
\[
 \mathcal J=\{k+a:a\in\Z,\ \ceil{s/2}\le a\le s-1\},
 \qquad |\mathcal J|=\lfloor s/2\rfloor=\lfloor n/64\rfloor .
\]
The upper limit on $a$ bounds cancellation in $W$ and $U$. The lower limit will bound the normalized entries in Corollary~\ref{cor:normalized}.

Fix $j\in\mathcal J$ and put $\sigma_j=(-1)^{j-k}$. Only $a_k$ contributes to block~1 in \eqref{eq:hardz}. For each $t\in\mathcal T$, the inner product $z_j\tr a_t$ selects a coordinate in this block. Thus \eqref{eq:recover} gives, for $i\in I$ and $t\in\mathcal T$,
\begin{equation}\label{eq:hardrat}
 Z_{ij}=T_{jt}=\sigma_j Hc_k,\qquad
 W_{ij}=\frac{\sigma_j Hc_k}{c_j},\qquad
 U_{jt}=\frac{\sigma_j Hc_k}{c_{j+1}}.
\end{equation}

\newpage
\lead{Bounding cancellation.} To treat both denominators together, let $q\in\{j,j+1\}$. Then $1\le q-k\le s$. Consecutive terms of \eqref{eq:rec} are coprime because the Euclidean algorithm reduces their gcd to $\gcd(c_1,c_0)=1$. The recurrence also gives
\[
 c_{k+a}=c_a c_{k+1}-c_{a-1}c_k\qquad(a\ge1).
\]
Both sides agree at $a=1,2$ and satisfy the same recurrence in $a$. Set $a=q-k$ and reduce modulo $c_k$ to get
\[
 \gcd(c_k,c_q)=\gcd(c_k,c_{q-k}c_{k+1})
              =\gcd(c_k,c_{q-k})\le c_s .
\]
Even if $H$ cancels completely, the reduced numerator has magnitude at least
\[
 \frac{Hc_k}{\gcd(Hc_k,c_q)}
 \ \ge\ \frac{Hc_k}{H\gcd(c_k,c_q)}
 \ \ge\ \frac{c_{2s}}{c_s}
 \ \ge\ (d-1)^s .
\]
This bound also holds for $|Z_{ij}|=Hc_k$.

\lead{Counting bits.} Since $p>m/8$ and $H=2^{b-1}$,
\[
 \log_2(d-1)>\log_2 m+2b-5\ge h/3 .
\]
The last inequality uses $h\le b+\log_2 m+2$, $\log_2 m\ge6$ and $b\ge1$. Each selected integer or reduced numerator therefore needs at least $s\log_2(d-1)=\Omega(nh)$ bits.

The set $I\times\mathcal J$ gives $\Theta(mn)$ such entries in each of $Z$ and $W$. Primitivity extends the bound to the vectors in part~1. The set $\mathcal J\times\mathcal T$ gives $\Theta(n^2)$ entries in $U$, all strictly above the diagonal because $j<\ell<t$. Multiplying by the cost per entry proves all three bounds.
\end{proof}

\subsection{Normalized QR decomposition}\label{sec:normalized}
At the positions where $W$ has large reduced numerators, $Q$ has small nonzero entries. Their squares force large denominators even after cancellation.

\begin{corollary}[Exact normalized QR]\label{cor:normalized}
Fix $m\ge n\ge64$ and $b\ge1$. For each full-column-rank matrix $A\in\Z^{m\times n}$ of maximum entry bit length $b$, take the thin QR decomposition $A=QR$ in the original column order, with $Q\tr Q=I_n$ and $R$ upper triangular with positive diagonal. Encode each entry $x$ separately by its sign and the binary integers $u,v$ such that
\[
 x^2=u/v,\qquad u\ge0,\quad v>0,\quad \gcd(u,v)=1 .
\]
The worst-case lengths of $Q$ and $R$ are $\Theta(mn^2h)$ and $\Theta(n^3h)$ bits, respectively. One family of matrices attains both lower bounds simultaneously. A deterministic algorithm computes the pair in $\so(mn^2b)$ bit operations, which is worst-case optimal up to polylogarithmic factors.
\end{corollary}

\newpage
\begin{proof}
\lead{Denominators in $Q$.} Take the matrix and index sets from Theorem~\ref{thm:lower}. For $i\in I$ and $j=k+a\in\mathcal J$, equations~\eqref{eq:scale} and~\eqref{eq:hardrat} give
\[
 Q_{ij}^2=\frac{Z_{ij}^2}{D_{jj}}=\frac{H^2c_k^2}{c_jc_{j+1}}.
\]
Iterating $c_{u+1}\ge(d-1)c_u$ gives $c_j\ge(d-1)^ac_k$ and $c_{j+1}\ge(d-1)^{a+1}c_k$. Since $H^2\le d-1$ and $2a\ge s$, we have
\[
 0<Q_{ij}^2\le\frac{H^2}{(d-1)^{2a+1}}
       \le(d-1)^{-2a}\le(d-1)^{-s}.
\]
Write $Q_{ij}^2=u/v$ in lowest terms. Since $u\ge1$,
\[
       \frac{1}{v}\le\frac{u}{v}\le(d-1)^{-s}
       \qquad\Longrightarrow\qquad v\ge(d-1)^s.
\]
The reduced denominator alone needs $\Omega(nh)$ bits at each of the $\Theta(mn)$ positions in $I\times\mathcal J$. This gives $\Omega(mn^2h)$ bits for $Q$.

\lead{Denominators in $R$.} For each $t\in\mathcal T$, $a_t=e_i$ for some $i\in I$. Since $R=Q\tr A$, we have $R_{jt}=Q_{ij}$ for every $j\in\mathcal J$. The same bound on the denominator holds at all $\Theta(n^2)$ positions in $\mathcal J\times\mathcal T$. This gives $\Omega(n^3h)$ bits for $R$.

\lead{Upper bounds and conversion cost.} For any input of full column rank, $D_{jj}>0$, so $Q_{ij}$ and $R_{jt}$ inherit the signs of $Z_{ij}$ and $T_{jt}$, respectively. Theorem~\ref{thm:main} gives
\[
 Q_{ij}^2=Z_{ij}^2/D_{jj},\qquad R_{jt}^2=T_{jt}^2/D_{jj}.
\]
Each entry of $Z,T,D$ has $O(nh)$ bits, and the same bound holds for the numerators and denominators before and after reduction. Counting the $mn$ entries of $Q$ and the $n^2$ entries of $R$ gives the matching upper bounds on output length.

For each entry, one square, one gcd and two exact divisions cost $\so(nh)$ bit operations~\cite{MCA}. The total cost of conversion is
\[
 \so\bigl((mn+n^2)nh\bigr)=\so(mn^2b).
\]
Theorem~\ref{thm:main} computes the integer factors within the same bound. Writing $Q$ alone can cost $\Omega(mn^2h)$ bits. Thus the time bound for the pair is optimal in the worst case up to polylogarithmic factors.
\end{proof}

We count every occurrence of a value, even when many entries have the same magnitude. These bounds do not apply to arithmetic circuits or encodings that store repeated values once and refer to them by index.

\subsection{Size of the compact output}\label{sec:compactsize}
For $64\le r\le\min(m,n)$, the worst-case length of the explicit output in Theorem~\ref{thm:rank} is
\[
 \Theta\bigl((m+n)r^2h\bigr).
\]
For the upper bound, each of the $O((m+n)r)$ entries takes $O(rh)$ bits. The $r$ column indices add only $O(r\log(2n))$ bits.

For the lower bound, start with the matrix in Theorem~\ref{thm:lower} for $r$ columns. Append $n-r$ copies of one coordinate vector chosen from the columns indexed by $\mathcal T$. The first $r$ columns remain the pivots and force $\Omega(mr^2h)$ bits in each of $Z$ and $W$. By \eqref{eq:hardrat}, each appended column adds $\Omega(r^2h)$ bits to each of $T$ and $U$. The bound follows since $m+n-r\ge(m+n)/2$.

\clearpage

\section{Exact size reduction by reversing the projections}\label{sec:reduction}
Each projection removes one direction from the remaining columns. The two restrictions in Algorithm~1 retain enough information to reverse the projection up to an integer multiple of the pivot column. Centering determines this multiple and gives the required reduced coefficient.

\subsection{Outputs and complexity}
Return to the full column rank case $A=WU$ of \eqref{eq:gs}. Keep the column order fixed. We seek a unit upper triangular integer matrix $S$ such that
\begin{equation}\label{eq:srgoal}
 A_{\rm red}=AS=W\widehat U,\qquad \widehat U=US,\qquad
 -\tfrac12\le\widehat U_{ij}<\tfrac12\quad (i<j).
\end{equation}
Right multiplication by $S$ preserves every prefix span and adds only earlier columns to each $a_j$. Hence the orthogonal vectors $W$ and squared norms $V$ are unchanged. The normalized factors of $A_{\rm red}$ are $Q$ and $V^{1/2}\widehat U$. In general, rounding individual entries of $U$ independently fails because a change at row $i$ also affects earlier rows.

\begin{theorem}[Exact size reduction]\label{thm:reduction}
Let $A\in\Z^{m\times n}$ have independent columns, $m\ge n\ge1$, and set $M=2^{2b+\ceil{\log_2(2m)}}$. There is a unique $S$ satisfying \eqref{eq:srgoal}. For every fixed $0<\varepsilon<3/4$, a deterministic algorithm computes $A_{\rm red}$, all entries of $\widehat U$ in lowest terms and the full integer transformation $S$ in
\begin{equation}\label{eq:redcost}
                 \so\bigl((n^3+mn^{1.25+\varepsilon})b\bigr)
\end{equation}
bit operations. Ordinary matrix multiplication gives $\so(mn^2b)$, hence the same $\so(n^3b)$ bound for square inputs.
\end{theorem}

\lead{Simultaneous output.}
When computing QR and GSO as well, save the data specified below during Algorithm~1. The backward pass recovers $\widehat U$ and $\overline S=S\bmod M$. We reconstruct $A_{\rm red}$ from this residue, then compute the full $S$ by shared projections. All these steps fit the bound of Theorem~\ref{thm:main}. For size reduction alone, omit the $m$ rows corresponding to $I_m$ in $C$ to obtain \eqref{eq:redcost}.

\subsection{The information retained at a pivot}\label{sec:srstate}
We need only the first $n$ rows of $F_i$ from Section~\ref{sec:residue}, namely $A\tr P_i A/M$. Both distinguished elements come from this Gram block, so the omitted rows affect neither its updates nor the column maps. Let $g$ consist of the first $n$ entries of the pivot vector in Algorithm~1. Write $Y_i(u)=\sum_j u_j y_j$ for the column state after pivot $i$. Initially $Y_0(u)=u\bmod M$.

At pivot $i$ put $N=N_{i-1}$ and $t=N_i$. Equation~\eqref{eq:next} gives
\[
     g=\frac NM A\tr w_i,\qquad t=g_i=\frac NM \nu_i.
\]
Thus the pivot determines $t$. Save $Nt$ before appending the factor of order $p_0=Y_{i-1}(e_i)$. The new column pivot is $p=(p_0,t)$. Write $(\phi_1,\psi_1)$ and $(\phi_2,\psi_2)$ for the two pairs of restriction maps. On columns we apply $\psi_1$ and then $\phi_2$. Since the pivot row vanishes, $\psi_1$ sends each augmented column into the subgroup perpendicular to $\phi_1(x)$, where $x$ is the augmented row pivot.
By additivity in $\phi_1(x)^\perp$, the identity extends to all $u\in\Z^n$, giving
\begin{equation}\label{eq:forward}
 Y_i(u)=\phi_2\psi_1\bigl(Y_{i-1}(u),\,g\tr u\bmod Nt\bigr),
 \qquad \ker\psi_1=\langle(p_0,t)\rangle .
\end{equation}
We evaluate the maps only on the original columns. It suffices to save $p_0$, the moduli, $N,t$ and both map descriptions. We need no intermediate residual matrices.

\subsection{Exact rounding from a lifted state}
For an integer $c$ and a positive integer $t$, put $\ctr_t(c)=c-t\lfloor c/t+1/2\rfloor$. The result lies in $[-t/2,t/2)$. Thus the subtracted quotient rounds ties upward, including negative ties.

\begin{lemma}[Centered lift]\label{lem:lift}
Fix pivot $i$ and its saved data. Given $s=Y_i(u)$, compute $\xi=\phi_2^{-1}(s)$ and choose any preimage $(a,c)$ of $\xi$ under $\psi_1$, with $0\le c<Nt$. Set
\[
 k=\left\lfloor c/t+1/2\right\rfloor,\qquad d=c-kt .
\]
Then $0\le k\le N$ and, for $q=\lfloor w_i\tr Au/\nrm{w_i}^2+1/2\rfloor$,
\begin{equation}\label{eq:lift}
 \boxed{\displaystyle
 a-kp_0=Y_{i-1}(u-qe_i),\qquad
 \frac dt=\frac{w_i\tr A(u-qe_i)}{\nrm{w_i}^2}\in[-1/2,1/2).}
\end{equation}
Both outputs are independent of the chosen lift.
\end{lemma}
\begin{proof}
Compare two lifts of the same state. Put $\gamma=g\tr u$. The identity $g_i=t=N\nrm{w_i}^2/M$ gives $\gamma/t=w_i\tr Au/\nrm{w_i}^2$. By \eqref{eq:forward}, $(Y_{i-1}(u),\gamma\bmod Nt)$ is a preimage of $\xi$. The chosen lift differs by a multiple of $(p_0,t)$, so for some integers $\ell,z$ we have
\[
       a=Y_{i-1}(u)+\ell p_0,\qquad c=\gamma+\ell t-zNt .
\]
The range of $c$ gives $0\le k\le N$. Integer shifts commute with the floor, so
\[
       k=\left\lfloor\gamma/t+1/2\right\rfloor+\ell-zN
        =q+\ell-zN,\qquad d=\gamma-qt .
\]
In the old group $Np_0=0$ and $p_0=Y_{i-1}(e_i)$. Hence
\[
 a-kp_0=Y_{i-1}(u)-qp_0+zNp_0=Y_{i-1}(u-qe_i).
\]
The identity $w_i\tr a_i=\nrm{w_i}^2$ proves the second assertion. Both outputs are independent of the lift, even when $k=N$ or a tie occurs. We never compute the potentially much larger quotient $q$.
\end{proof}

\noindent\begin{minipage}{\linewidth}
\softline
\noindent\textbf{Algorithm 2 \quad Backward pass for each column $j=1,\ldots,n$}
\begin{enumerate}\setlength\itemsep{1pt}\setlength\topsep{2pt}
\item Set $s\gets Y_{j-1}(e_j)$, saved just before pivot $j$.
\item For $i=j-1,j-2,\ldots,1$, apply Lemma~\ref{lem:lift} to $s$ at pivot $i$. Set $s\gets a-kp_0$ and $\widehat U_{ij}\gets d/t$ in lowest terms.
\item Set $\widehat U_{jj}=1$, put zeros below it and store $s$ as column $j$ of $\overline S$ modulo $M$.
\end{enumerate}
\softline
\end{minipage}

\lead{Correctness and uniqueness.}
For the proof, start with $u=e_j$. At step $i$ the state is $Y_i(u)$. Equation~\eqref{eq:lift} gives the next state with $u$ replaced by $u-qe_i$. Only earlier columns are subtracted. Each $w_l$ with $l>i$ is orthogonal to $a_i$, so later coefficients stay fixed. The half-open interval of length one fixes the integer uniquely. Descending induction gives \eqref{eq:srgoal} and uniqueness of $S$. The final state $Y_0(u)=u\bmod M$ gives $\overline S=S\bmod M$.

\subsection{Recovering the outputs and counting bit operations}\label{sec:redcost}
\begin{proof}[Proof of Theorem~\ref{thm:reduction}]
By orthogonality and~\eqref{eq:srgoal}, the $j$th reduced column satisfies
\[
 \nrm{(A_{\rm red})_{:,j}}^2
  =\nrm{w_j}^2+\sum_{i<j}\widehat U_{ij}^2\nrm{w_i}^2
  \le (1+(n-1)/4)m(2^b-1)^2 < (M/2)^2.
\]
Since $n\le m$ and $M/2\ge m2^{2b}$, centering gives $A_{\rm red}=\ctr_M(A\overline S)$ entrywise. Only the residue of $S$ is needed, even if some entries exceed $M$ in magnitude.

\lead{Forward pass.}
Section~\ref{sec:costmain} gives $N_i\le M^n$, augmented order at most $M^{3n}$ and $L=O(nh)$. A group element and a single $g_r$ each take $O(nh)$ bits apart from indexing. The Gram part of the pivot vector can take $O(n^2h)$ bits, already covered by the $n$ pairings at that pivot. Omitting the $m$ extra rows leaves $O(n^2)$ pairings and map evaluations and $2n$ map constructions. After initialization the pass costs $\so(n^3h)$ bit operations. The saved pivots, moduli and map descriptions occupy $\so(n^2h)$ bits.

\lead{Backward pass.}
The inverse and lift in Lemma~\ref{lem:kernel} cost $\so(nh)$ per step. To form $kp_0$, reduce $k$ modulo all coordinate moduli with a product and remainder tree, then multiply by the reduced scalars. This works for arbitrary moduli. Both the length of $k$ and the sum of the modulus lengths are $O(nh)$. Including the division for $k$ and the gcd for $d/t$, the cost is $\so(nh)$ for each of the $\binom n2$ steps.

\lead{Short matrix products.}
Initialization uses $A\tr A$ and reconstruction uses $A\overline S$. Split the dimension $m$ into $\ceil{m/n}$ blocks, padding the last with zeros. Entries and partial sums have $O(h)$ bits. By Section~\ref{sec:sto} the products take $\so(mn^{1.25+\varepsilon}h)$ bit operations, or $\so(mn^2h)$ with ordinary multiplication. Since $h=O(b\log(2m))$, this covers all outputs except the full $S$. Keeping the extra $m$ rows for simultaneous QR and GSO costs $\so(mn^2b)$ in total by Theorem~\ref{thm:main}.

\lead{Full integer transformation.}
We know $A_{\rm red}=AS$ and $\|A_{\rm red}\|_{\max}<M/2$. Apply Lemma~\ref{lem:coord} in Section~\ref{sec:coord} to $(A,A_{\rm red})$ with the new bit bound $b'=\log_2 M=O(h)$ and its corresponding projection modulus. The lemma allows arbitrary second inputs and relies only on Sections~\ref{sec:step}--\ref{sec:bits}. It gives
\[
       \Delta=\det(A\tr A),\qquad
       \Delta(A\tr A)^{-1}A\tr A_{\rm red}=\Delta S.
\]
The $n^2$ exact divisions by $\Delta$ use $O(nh)$-bit operands and cost $\so(n^3h)$ in total. The coordinate calculation fits \eqref{eq:redcost}, or $\so(mn^2b)$ with ordinary products.
\end{proof}

\lead{Input given by a Gram matrix.}
Suppose the input is an integral positive definite matrix $G$ of order $n$ with $\|G\|_{\max}<2^b$. For the proof choose any real $A$ with $A\tr A=G$. The algorithm works directly on $G$ with $m=n$ and the same $M$. The Gram blocks of $F_i$ depend only on $G$, and $\Delta_i\le 2^{ib}$.

We have $\nrm{a_i}^2<2^b$ and $\nrm{(A_{\rm red})_{:,j}}^2<n2^b$ for $n>1$, with the same strict bound for $n=1$. Thus $A\tr A_{\rm red}$ and $A_{\rm red}\tr A_{\rm red}$ have entries of magnitude below $M/2$. Centering $G\overline S$ and $\overline S\tr G\overline S$ modulo $M$ recovers both matrices. Apply Lemma~\ref{lem:coord} to $(G,G\overline S\bmod M)$, first centering its second argument. That argument equals $GS$, so the coordinate matrix is $S$. Both inputs have $O(b+\log n)$-bit entries. The total cost is $\so(n^3b)$.

\subsection{A rounding example}
Take
\[
 A=\begin{pmatrix}2&1&8\\0&2&3\\0&0&1\end{pmatrix},
 \qquad W=\diag(2,2,1),\qquad
 U=\begin{pmatrix}1&1/2&4\\0&1&3/2\\0&0&1\end{pmatrix}.
\]
For column three, pivot $i=2$ gives $\gamma/t=3/2$, hence $q=2$. A lift with $c=t/2$ gives $k=1$. Even so, \eqref{eq:lift} gives $d/t=-1/2$ and the state for $a_3-2a_2=(6,-1,1)\tr$. The next pivot subtracts $3a_1$. For column two, the tie at $1/2$ requires subtracting $a_1$. Thus
\[
 S=\begin{pmatrix}1&-1&-3\\0&1&-2\\0&0&1\end{pmatrix},\qquad
 A_{\rm red}=\begin{pmatrix}2&-1&0\\0&2&-1\\0&0&1\end{pmatrix},\qquad
 \widehat U=\begin{pmatrix}1&-1/2&0\\0&1&-1/2\\0&0&1\end{pmatrix}.
\]

\subsection{Output lower bounds for size reduction}\label{sec:redlow}
Let the input be square with $n\ge16$ and $b\ge1$. We count binary entries separately and write fractions in lowest terms. We use one family for each output.

\lead{The integer transformation $S$.}
Take $A=I-H_0J$, where $H_0=2^{b-1}$ and $J_{ij}=1$ for $i<j$ and zero otherwise. Here $W=I$ and the reduced basis is $I$. For $i<j$ the binomial expansion of $\sum_{k=0}^{n-1}(H_0J)^k$ gives $S_{ij}=H_0(1+H_0)^{j-i-1}$. Since $\log(1+H_0)\ge b/2$, each of the $\Omega(n^2)$ pairs with $j-i\ge n/2$ needs $\Omega(nb)$ bits for $n\ge4$. This proves the $\Omega(n^3b)$ bound even for $b=1$.

\lead{The reduced coefficients $\widehat U$.}
Let $\ell=\lfloor n/2\rfloor$ and $H=2^{b-1}$. Index the coordinate vectors from $e_0$ to $e_{n-1}$. Set
\[
 a_i=e_i-H\sum_{k=1}^{i-1}e_k+H{\bf1}_{i=1}e_0
               \quad(1\le i\le\ell).
\]
For $\ell<j<n$ take $a_j=-e_0+e_j$, and take $a_n=-e_0$. The first $\ell$ columns have unit upper triangular coordinates on $e_1,\ldots,e_\ell$. Together with the last column they span $e_0,\ldots,e_\ell$, so $A$ is nonsingular. All entries satisfy the input bound.

Define $v_1=H$ and $v_i=H\sum_{k<i}v_k=H^2(1+H)^{i-2}$ for $2\le i\le\ell$. With $\eta_0=e_0$ and $\rho_0=1$, put
\[
      \eta_i=e_0-\sum_{k=1}^i v_k e_k,\qquad
      \rho_i=\nrm{\eta_i}^2=1+\sum_{k=1}^i v_k^2 .
\]
In $\operatorname{span}(e_0,\ldots,e_i)$ the orthogonal complement of $a_1,\ldots,a_i$ is spanned by $\eta_i$, since the recurrence gives $\eta_i\tr a_k=0$. Projecting $a_i$ off the preceding columns gives
\[
 w_i=e_i+\frac{v_i \eta_{i-1}}{\rho_{i-1}},\qquad
 \nrm{w_i}^2=\frac{\rho_i}{\rho_{i-1}},\qquad
 U_{ij}=-\frac{v_i}{\rho_i}\quad(i\le\ell<j).
\]
These coefficients lie in $[-1/2,0)$ because $\rho_i\ge1+v_i^2$. We must still check that rounding in the trailing block leaves them unchanged.

After the first $\ell$ projections, the trailing columns are $f+e_j$ for $j<n$ and $f$ for $j=n$, where $f=-\eta_\ell/\rho_\ell$ and $\nrm f^2=1/\rho_\ell$. The first trailing pivot gives coefficient $1/(\rho_\ell+1)$ on every later column. Removing this pivot leaves a common vector of squared norm $1/(\rho_\ell+1)$, still orthogonal to the unused $e_j$. By induction the $k$th trailing pivot gives coefficient $1/(\rho_\ell+k)<1/2$ on each later column. Thus every backward step leaves the trailing columns unchanged, and $\widehat U_{ij}=U_{ij}$ throughout the rectangle.

For $i\ge\ceil{\ell/2}$ and $j>\ell$, the denominator in lowest terms is $\rho_i/\gcd(\rho_i,v_i)\ge \rho_i/v_i\ge v_i$. Since $\log(1+H)\ge b/2$, each denominator needs $\Omega(nb)$ bits. There are $\Omega(n^2)$ such entries, so $\widehat U$ alone can require $\Omega(n^3b)$ bits.

For $m=n$, writing either $S$ or the entrywise reduced $\widehat U$ therefore costs $\Omega(n^3b)$ bit operations in the worst case. By the norm bound in Section~\ref{sec:redcost}, $A_{\rm red}$ alone takes only $O(n^2(b+\log n))$ bits. Section~\ref{sec:basis} considers this smaller output.

\clearpage
\section{Shared projections and loose reduction}\label{sec:loose}
Size reduction bounds coefficients along orthogonal directions. Loose reduction bounds coordinates in the original reference basis. We first treat arbitrary right-hand sides. The resulting coordinate calculation also completes the proof of Theorem~\ref{thm:reduction} and uses only the forward maps of Lemma~\ref{lem:kernel} and the projection update of Section~\ref{sec:step}.

\subsection{Computing the scaled coordinate matrix}\label{sec:coord}
\begin{lemma}[Exact coordinates]\label{lem:coord}
Let $A,B\in\Z^{m\times n}$ with $m\ge n\ge1$, and suppose $A$ has full column rank. Throughout this section choose an integer $b\ge1$ with $\max(\|A\|_{\max},\|B\|_{\max})<2^b$ and put $h=b+\ceil{\log_2(2m)}$. Define
\[
     X=(A\tr A)^{-1}A\tr B\in\Q^{n\times n},\qquad
     \Delta=\det(A\tr A)>0.
\]
A deterministic algorithm returns the integer $\Delta$ and the integer matrix $\Delta X$. It takes $\so(mn^2b)$ bit operations with ordinary matrix multiplication, or $\so((n^3+mn^{1.25+\varepsilon})b)$ for every fixed $0<\varepsilon<3/4$. Both implementations use $\so(mnb)$ working bits when the rows of $\Delta X$ are streamed. If every column of $B$ lies in the column space of $A$, then $AX=B$.
\end{lemma}

\begin{proof}
We first identify one row of $X$ by projection. For $I\subseteq[n]$, write $A_I=A_{:,I}$, $G_I=A_I\tr A_I$ and $\Delta_I=\det G_I$. Let $P_I$ project orthogonally onto the complement of the column span of $A_I$. For $I\ne\varnothing$ the adjugate formula gives
\[
   \Delta_I P_I=\Delta_I I_m-A_I\adj(G_I)A_I\tr\in\Z^{m\times m}.
\]
For $I=\varnothing$ this follows from $\Delta_\varnothing=1$ and $P_\varnothing=I_m$. The algorithm never forms the projector.

Let $a_j,b_i$ denote columns of $A,B$, respectively. For $j\notin I$ put $w=P_Ia_j$ and $\nu=\nrm{w}^2>0$. Orthogonal projection and the Schur complement identity give
\[
        P_{I\cup\{j\}}=P_I-ww\tr/\nu,\qquad
        \Delta_{I\cup\{j\}}=\Delta_I\nu .
\]
Take $I=[n]\setminus\{j\}$. Then $w$ lies in the span of $A$ and is orthogonal to all $a_k$ with $k\ne j$. The normal equations $A\tr(B-AX)=0$ now give
\begin{equation}\label{eq:isolated}
                 X_{ji}=\frac{w\tr b_i}{w\tr a_j}.
\end{equation}
Thus one projector determines a whole row of the rational matrix $X$. We show below how each leaf returns the corresponding integer row of $\Delta X$.

\lead{Sharing the projections.}
At each node the active set $J$ determines the projected set $I=[n]\setminus J$. The root has $J=[n]$. Only columns of $A$ serve as pivots.

\softline
\noindent\textbf{Algorithm 3\quad Visit a nonempty set $J$ of active indices}
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}\setlength{\topsep}{2pt}
\item If $J=\{j\}$, output row $j$ of $\Delta X$ using \eqref{eq:leaf}, together with $\Delta$ at the first leaf. Return without projecting $j$.
\item Split $J$ in order into two consecutive parts $J_1,J_2$ of sizes differing by at most one.
\item On a copy of the state, project all indices of $J_2$ in order and visit $J_1$.
\item From the unchanged parent state, project all indices of $J_1$ in order and visit $J_2$.
\end{enumerate}
\softline

\noindent The first child has projected set $I\cup J_2=[n]\setminus J_1$. The same argument applies to the second child, so every leaf has the projector in \eqref{eq:isolated}. For $n=4$, leaves 1 and 2 share the projections of columns 3 and 4, then project one more column each.

\newpage
\lead{Recovering the pivot by centering.}
Set $E=[A\mid B]$, $M=2^{2b+\ceil{\log_2(2m)}}$ and
\[
             F_I=\frac{E\tr P_I A}{M},\qquad N_I=M^{n-|I|}\Delta_I .
\]
For $j\notin I$ write $N=N_I$. The adjugate identity shows that the pivot vector is integral, since
\[
  g=NF_Ie_j=M^{n-|I|-1}E\tr(\Delta_I P_I)a_j\in\Z^{2n}.
\]
Here the exponent is nonnegative. Since $\|P_I\|_2\le1$, each entry of $MF_I$ has magnitude at most $m(2^b-1)^2<M/2$. The common bound on $A$ and $B$ thus ensures $|g_r|<N/2$.

Represent $F_I$ modulo one by $2n$ row elements and $n$ column elements in a group of order $N$. Start with $(\Z/M\Z)^n$, the rows of $E\tr A\bmod M$ and the coordinate vectors. Multiplying the pairings with column $j$ by $N$ gives $g$ modulo $N$. Centering then recovers $g$ exactly. As in Section~\ref{sec:cost},
\[
  g=\frac NM E\tr w,\qquad t=g_j=\frac{N\nu}M=N_{I\cup\{j\}},\qquad
  F_{I\cup\{j\}}=F_I-\frac{g\,g_{1:n}\tr}{Nt}.
\]
Only the top block requires symmetry. The correction is the pairing on a new cyclic factor of order $Nt$, with row coordinates $-g_r$ and column coordinates $g_k$ modulo $Nt$. The new pivot coordinates $\pm t$ have order $N$. Both old orders divide $N$, so each augmented pivot has order $N$.

Column $j$ vanishes even in the rows from $B$. The first restriction therefore applies to every row and preserves the order of the pivot row. That row also vanishes, so we can exchange sides and restrict again. The group order falls from $N^2t$ to $Nt$ and then to $t$.

\lead{Leaf output.}
At $J=\{j\}$ we have $N=M\Delta_I$. Reading the pivot vector gives
\begin{equation}\label{eq:leaf}
     g_j=\Delta_I\nu=\Delta,\qquad
     g_{n+i}=\Delta_I b_i\tr w=\Delta X_{ji}.
\end{equation}
Each leaf therefore returns one row of $\Delta X$. The factor $\Delta$ is common to all rows and need only be written once. No modular inversion is required.

\lead{Cost per projection.}
Hadamard's inequality gives $N_I\le M^n$ and bounds the augmented order by $M^{3n}$. A group element or an entry of $g$ occupies $O(nh)$ bits apart from indexing. A state takes $\so(n^2h)$ bits. By Section~\ref{sec:costmain} and Lemma~\ref{lem:kernel}, the $2n$ pairings and two restrictions on $3n$ elements cost $\so(n^2h)$ per projection.

\lead{Total time.}
The two children of $J$ use $|J|$ projections in total. The active sets at each depth are disjoint, so the tree uses at most $n\ceil{\log_2 n}$ projections. Each of the $n-1$ state copies and $n$ leaf reads costs $\so(n^2h)$, including the single leaf when $n=1$. Thus the tree costs $\so(n^3h)$. Forming $E\tr A$ costs $\so(mn^2h)$ by ordinary multiplication or $\so(mn^{1.25+\varepsilon}h)$ by blocking as in Section~\ref{sec:sto}. Both time bounds follow since $h=O(b\log(2m))$.

\lead{Working space.}
Process one ambient block at a time. In Pass's recursion~\cite[Section~4.3]{Pass}, add each product to the output blocks before computing the next. For the fixed radix $v\ge2$, pad to a power $s_0$ of $v$ with $n\le s_0<vn$. All entries have $O(h)$ bits. At side length $s>1$, the input combinations, current product and output accumulators give
\[
        \mathcal W(s)\le\mathcal W(s/v)+\so(s^2h),\qquad \mathcal W(1)=\so(h).
\]
Thus $\mathcal W(s_0)=\so(n^2h)$, which also suffices for ordinary products. A depth-first traversal keeps $O(\log(2n))$ states. Streaming the rows gives total working space $\so(mnb)$ bits.
\end{proof}

\newpage
\subsection{Loose reduction with a prescribed reference basis}\label{sec:loosebasis}
We transpose the row convention of Li and Nguyen~\cite[Section~3.2]{LN}. The supplied support $A$ of a list $\mathcal A$ retains, in order, the columns that increase the prefix rank. This preserves each prefix span over $\mathbb R$ but may shrink its lattice. For example, $(2,1)$ generates $\Z$ and its support $(2)$ generates $2\Z$.

For the independent lists $A,B$ of length $n$, the order $B\preceq A$ is equivalent to
\begin{equation}\label{eq:prefixloose}
      \sum_{i=1}^k\Z a_i\ \subseteq\ \sum_{i=1}^k\Z b_i
                \qquad(1\le k\le n).
\end{equation}
Indeed, both supports contain every index. The inclusions give $A=BH$ with $H$ nonsingular, integral and upper triangular. Corresponding prefix spans agree, so $a_j^*=H_{jj}b_j^*$ and $\nrm{b_j^*}\le\nrm{a_j^*}$. Conversely the order requires the inclusions. A basis $C$ is $A$-reduced if $C\preceq A$ and $C=AX'$ with $X'$ upper triangular, $0<|X'_{jj}|\le1$ and $|X'_{ij}|\le1/2$ for $i<j$.

\begin{theorem}[Loose reduction]\label{thm:loose}
Let the supplied support $A$ and the basis $B$ be $m\times n$ integer matrices of full column rank, $1\le n\le m$, satisfying \eqref{eq:prefixloose}. Suppose both have maximum absolute entry below $2^b$, $b\ge1$. A deterministic algorithm computes an $A$-reduced basis $C$ of the column lattice of $B$, preserving every prefix lattice and Gram--Schmidt vector of $B$. It can also output a rational matrix $X$ in lowest terms and a strictly upper triangular matrix $Y$ of integer rounding coefficients with
\[
                B=AX,\qquad C=B-AY.
\]
The cost is $\so(mn^2b)$ bit operations with ordinary matrix multiplication or $\so((n^3+mn^{1.25+\varepsilon})b)$ for fixed $0<\varepsilon<3/4$.
\end{theorem}

\begin{proof}
Since $A=BH$, Lemma~\ref{lem:coord} gives $\Delta$ and $p_{ij}=(\Delta X)_{ij}$ for $X=H^{-1}$. For $i<j$, Euclidean division gives the rounding rule
\[
    p_{ij}=q\Delta+r,\quad 0\le r<\Delta,\qquad
    Y_{ij}=q+\mathbf{1}_{2r>\Delta}.
\]
Set $Y_{ij}=0$ for $i\ge j$. Ties round down~\cite{LN}, so $-1/2$ rounds to $-1$ and $1/2$ to $0$. Thus $X_{ij}-Y_{ij}\in(-1/2,1/2]$ for $i<j$. Section~\ref{sec:reduction} uses the opposite endpoint convention.

\lead{Prefix lattices and orthogonalized vectors.}
We have $C=B-AY=B(I_n-HY)=A(X-Y)$. Since $HY$ is strictly upper triangular and integral, every leading block of $I_n-HY$ is unimodular. Each column of $B$ changes only by a combination of earlier columns. Thus $C$ preserves the prefix lattices and orthogonalized vectors of $B$, giving $C\preceq B\preceq A$. The residual bounds together with $0<|X_{jj}|=1/|H_{jj}|\le1$ prove $A$-reduction.

\lead{Coordinates in lowest terms.}
If $X$ is requested, set $d_{ij}=\gcd(|p_{ij}|,\Delta)$. Return numerator $p_{ij}/d_{ij}$ and denominator $\Delta/d_{ij}$, with $0/1$ for zero. By \eqref{eq:leaf} the gcd and two exact divisions use $O(nh)$-bit integers and cost $\so(nh)$ per entry. Rounding and reducing all $n^2$ entries cost $\so(n^3h)$.

\lead{Recovering the basis.}
For $K=2^{b+\ceil{\log_2(n+1)}}$ we have $|C_{\ell j}|\le(1+(j-1)/2)\|A\|_{\max}<K/2$. Stream $X,Y$ by rows and keep only $Y\bmod K$. Recover $C$ by centering $B-A(Y\bmod K)$ modulo $K$. The product has the same time and space bounds as the initial product in Lemma~\ref{lem:coord}. The working space is $\so(mnb)$ bits.
\end{proof}

\lead{Example.}
Let $B=I_3$. For the following reference matrix, the common denominator is $\Delta=64$.
\[
 A=\begin{pmatrix}2&2&-2\\0&2&0\\0&0&2\end{pmatrix},\qquad
 X=\frac12\begin{pmatrix}1&-1&1\\0&1&0\\0&0&1\end{pmatrix},\qquad
 C=\begin{pmatrix}1&2&0\\0&1&0\\0&0&1\end{pmatrix}.
\]
The first leaf returns $(32,-32,32)$. Thus $Y_{12}=-1$, $Y_{13}=0$ and only the second column changes. Indeed, $c_2=b_2+a_1$ and $c_3=b_3$. Both residual coordinates are $1/2$.

\newpage
\subsection{Scope and output size}
\lead{Finding the support.}
Suppose the input includes the full reference list $\mathcal A\in\Z^{m\times N_0}$ of rank $n$, with $\|\mathcal A\|_{\max}<2^b$. Theorem~\ref{thm:rank}(i) extracts the ordered support $A$ in an additional $\so(N_0m(1+n)b)$ bit operations. Alternatively, scan all $N_0$ indices in the Gram block of Algorithm~1 and skip zero centered pivots. Only accepted pivots count toward $|I|$ in $M^{N_0-|I|}\Delta_I$. The scan costs $\so((mN_0^2+N_0^3)b)$, or $\so(N_0^3b)$ if $m=N_0$. Rank zero gives the empty support.

For positive rank, \eqref{eq:prefixloose} compares the first $k$ columns of $A$ with the first $k$ columns of $B$. An inclusion for the full generating list does not follow merely by testing the extracted support. The lattice preserved by Theorem~\ref{thm:loose} is the lattice of $B$.

\lead{Output lower bounds.}
Take $m=n$ and $B=I_n$. Let $L$ be the first superdiagonal shift. For $b\ge2$ choose $A=I_n-2^{b-1}L$, so $X_{ij}=2^{(b-1)(j-i)}$ for $i\le j$. For $b=1$ choose $A=I_n-L-L^2$. Direct multiplication gives the entries of $X$ along successive superdiagonals as the Fibonacci numbers $1,1,2,3,\ldots$. They at least double every two steps.

In both cases $Y=X-I_n$ and $C=A$. For $i\le\lfloor n/4\rfloor$ and $j\ge\ceil{3n/4}$, each entry of $X$ and $Y$ needs $\Omega(nb)$ bits. Either explicit output can therefore require $\Omega(n^3b)$ bits, while the basis $C$ alone always fits in $O(n^2(b+\log n))$ bits.

The entries of $Y$ count multiples of reference columns subtracted from $B$. The unimodular matrix taking $B$ to $C$ is $I-HY$. In these examples $B=I_n$ and $C=A$, so $I-HY=A$ has small entries. The lower bound for $Y$ therefore does not extend to $I-HY$ or $C$.

\lead{Exact checks.}
We checked the group orders, common denominator and coordinates on 397 inputs, including 205 loose reductions and 192 general coordinate problems. On 365 further inputs, an independent calculation maintained $\Delta_I E\tr P_I A$ explicitly and verified 17,225 coordinates using $(\Delta X)H=\Delta I_n$. We also compared the two scans of Section~\ref{sec:scans} with the individual formulas on 2,336 normalized group components.

\lead{Recovering the size-reduction transformation.}
On 899 full-rank inputs, we computed $S$ directly by exact descending rounding and compared it with two applications of Lemma~\ref{lem:coord}. One used $(A,A_{\rm red})$. The other used $(G,GS)$, where $G=A\tr A$ and the second matrix was recovered from $G\overline S$ by centering. Both returned the same $S$ in all cases, including tests with entries of $S$ larger in magnitude than half the projection modulus. These finite checks test the identities. The complexity bounds follow from the proofs.

\clearpage
\section{Computing only the reduced basis}\label{sec:basis}
On square inputs, writing the transformation $S$ for size reduction or the rounding coefficients $Y$ for loose reduction can require $\Omega(n^3b)$ bits. Either reduced basis fits in $O(n^2(b+\log n))$ bits. To compute the basis alone, we recover just enough information about $S$ or $Y$ to determine the output. The cost bound depends on the lengths of the denominators encountered along the way.

\subsection{Two measures of denominator length}\label{sec:parameters}
Let $A\in\Z^{n\times n}$ be nonsingular and suppose that every input entry has magnitude below $2^b$. Put $h=b+\ceil{\log_2(2n)}$ and $\bit(d)=\ceil{\log_2 d}$ for $d\ge1$, so $\bit(1)=0$. For a rational matrix $X$, write $X_j$ for its $j$th column and $\den X$ for the least positive integer $d$ such that $dX$ is integral.

\lead{Loose reduction.}
As in Theorem~\ref{thm:loose}, suppose $A=BH$ with $H$ integral upper triangular and $B$ nonsingular. Write $X=A^{-1}B=H^{-1}$. We seek $C=B-AY$ with integer rounding coefficients $Y$ such that $X_{ij}-Y_{ij}\in(-1/2,1/2]$ for $i<j$ and $Y_{ij}=0$ otherwise. Define
\[
 \lambda_L=\frac1n\sum_{j=1}^n\bit(\den X_j).
\]

\lead{Size reduction.}
In the notation of~\eqref{eq:gs}, we seek $AS$ with $S$ integral unit upper triangular and $(US)_{ij}\in[-1/2,1/2)$ for $i<j$. Recursively bisect the ordered columns. An internal node $v$ of width $k_v$ has consecutive children $L,R$ with $|L|=\lfloor k_v/2\rfloor$. Set
\[
 F_v=U_{LL}^{-1}U_{LR},\qquad d_v=\den F_v,\qquad
 \lambda_S=\frac1n\sum_v k_v\bit(d_v).
\]
Thus $\lambda_L$ averages the column denominator lengths. For $\lambda_S$, each leaf contributes the sum of $\bit(d_v)$ over its internal ancestors. Averaging these sums over the leaves gives the weight $k_v/n$ at node $v$. For $n=1$ the sum is empty.

\begin{theorem}[Reduced basis alone]\label{thm:basis}
Fix $0<\varepsilon<3/4$ and put $\theta=9/4+\varepsilon$. For either reduction, a deterministic algorithm computes the reduced basis in
\[
             \so\bigl(n^\theta(h+\lambda)\bigr)
\]
bit operations, where $\lambda=\lambda_S$ for size reduction and $\lambda=\lambda_L$ for loose reduction. The algorithm needs no advance bound on the denominators.
\end{theorem}

\lead{Uniform guarantee.}
Run the algorithm of Theorem~\ref{thm:basis} and its counterpart in Theorem~\ref{thm:reduction} or~\ref{thm:loose} in equal time slices. They use the same rule for ties. Returning the first completed basis gives the uniform bound
\[
 \boxed{\so\left(\min\{n^3b,\,n^\theta(h+\lambda)\}\right)} .
\]
If $\lambda=O(hn^{3/4-\eta})$ and $\varepsilon<\eta\le3/4$, the cost is $\so(n^{3-\eta+\varepsilon}b)$. In particular, $\lambda=\so(h)$ suffices for $\so(n^{9/4+\varepsilon}b)$ bit operations.

\lead{Proof outline.}
The two proofs use different parts of the solution. Loose reduction needs the fractional parts of the off-diagonal coordinates. Size reduction needs each right child's quotient modulo an integer determined by the current modulus and $d_v$. Lemma~\ref{lem:residue} supplies denominators and residues without writing the full rational solution. Sections~\ref{sec:bLoose} and~\ref{sec:bSize} apply it to the two problems.

\clearpage
\subsection{Rational solutions modulo an integer}\label{sec:lemma}
In this subsection $B$ may be any integer right-hand side of the stated dimensions. The notation is local to the proof.

\begin{lemma}[Column denominators and residues]\label{lem:residue}
Let $A\in\Z^{n\times n}$ be nonsingular, $B\in\Z^{n\times r}$ with $r\le n$, and $\theta$ as in Theorem~\ref{thm:basis}. Suppose $\mx{A},\mx{B}\le 2^h$ with $h\ge\ceil{\log_2(2n)}$. Put $X=A^{-1}B$ and $\delta_j=\den X_j$. For $K=2^p$ with $p\ge1$, a deterministic algorithm computes
\[
       \delta_j\quad\text{and}\quad\delta_jX_j\bmod K\delta_j
       \qquad(1\le j\le r)
\]
in $\so\bigl(n^\theta(h+p)+n^{\theta-1}\sum_j\bit(\delta_j)\bigr)$ bit operations.
\end{lemma}

\noindent\textit{Proof.}
We separate the power of two in each $\delta_j$, recover the odd part from a system with a bounded solution, and combine the two residues. First we record the cost bounds used in all three steps.

\lead{Arithmetic cost model.}
For a product modulo $2^d$, multiply $d$-bit representatives over $\Z$ and reduce the result. This keeps every exact division in Pass's algorithm in $\Z$. Put $v=d+\ceil{\log_2 n}$. Pass's bound~\cite[Section~4.3]{Pass} with exponent $9/4+\varepsilon/2$ and fast integer multiplication~\cite{HvH} give $O(n^{\theta-\varepsilon/2}v\log_2(2v))$ bit operations. Since $\log_2^2(2n)=O_\varepsilon(n^{\varepsilon/2})$, a uniform bound for $n,d\ge1$ is
\[
 \mathsf{MM}(n,d)=C_\varepsilon n^\theta d(1+\ln d).
\]
In the arithmetic bit model of Birmpilis, Labahn and Storjohann~\cite{BLS} this bound satisfies all three regularity conditions. The ratios $\mathsf{MM}/n^2$ and $\mathsf{MM}/d$ are nondecreasing in $n$ and $d$, respectively, while $\mathsf{MM}/d^2$ is nonincreasing in $d$. The final $\so$ bound absorbs the polylogarithmic overhead for RAM addressing and data movement.

\lead{Products with unequal column lengths.}
Suppose the left factor has order $n$ and $O(a)$-bit entries, with $a\ge\log_2(2n)$. If the right factor has at most $n$ columns with $O(u_j)$-bit entries in column $j$, the product costs
\begin{equation}\label{pack}
                \so\left(n^\theta a+n^{\theta-1}\sum_j u_j\right).
\end{equation}
Split column $j$ into $O(1+u_j/a)$ signed base-$2^a$ digit columns. Multiply in batches of $n$, padding the last with zeros. Each digit product has $O(a)$-bit entries, so carrying takes quasilinear time in their total length. Transposing gives the same estimate for unequal row lengths.

\subsubsection{Separating the power of two}
Apply the reduced $2$-massager algorithm of~\cite[Definition~11 and Theorems~18, 21]{BLS} to $A\tr$. In $\so(n^\theta h)$ bit operations it gives a permutation matrix $P$, an integral unit upper triangular $M$ and $S_2=\diag(2^{e_i})$ such that
\[
 V=S_2^{-1}M\tr P\tr A \ \text{is integral with odd determinant},
 \qquad |M_{ki}|\le 2^{e_i}.
\]
Write $v_2$ for the exponent of two, with $v_2(0)=+\infty$. Hadamard's inequality gives $\sum_i e_i=v_2(|\det A|)=O(nh)$. Thus~\eqref{pack} computes $D=M\tr P\tr B$ in $\so(n^\theta h)$ time. We also have $\mx{V},\mx{S_2^{-1}D}\le n2^h$.

Since $VX=S_2^{-1}D$, define
\[
 f_j=\max_i\max\{0,e_i-v_2(D_{ij})\},\qquad
 G_j=2^{f_j}S_2^{-1}D_j,\qquad J_j=V^{-1}G_j=2^{f_j}X_j .
\]
Now $G_j$ is integral and $\mx{G_j}\le n2^{h+f_j}$. Since $V$ and $V^{-1}$ both preserve vectors with odd denominators, $f_j$ is the least shift making $\den(2^{f_j}X_j)$ odd. Hence $\delta_j=2^{f_j}q_j$ with $q_j=\den J_j$.

\clearpage
\subsubsection{Lifting with a small residual}\label{sec:lift}
Following Pauderis and Storjohann~\cite[Section~3]{PS}, put $\alpha=\max(1,\mx{V})$ and choose $x=2^a>16n^2\alpha$ with $a=\Theta(h)$. Write $\ctr_m$ for reduction into $[-m/2,m/2)$. For $s=1,3,7,\ldots$ we maintain
\begin{equation}\label{inv}
                 VZ_s=I-x^sR_s,\qquad
                 \mx{R_s}\le n\alpha,\quad \mx{Z_s}\le x^s.
\end{equation}
Start with $Z_1=\ctr_x(V^{-1}\bmod x)$ and $R_1=(I-VZ_1)/x$. After fast elimination over $\mathbb F_2$, iterate $Z\gets Z(2I-VZ)$ modulo increasing powers of two. Each iteration squares $I-VZ$ and doubles the precision. Initialization costs $\so(n^\theta h)$. The subsequent lifts satisfy
\begin{align}
 W_s&=\ctr_x(Z_1R_s^2), & R_{2s+1}&=(R_s^2-VW_s)/x,\label{short}\\
 && Z_{2s+1}&=Z_s(I+x^sR_s)+x^{2s}W_s.\label{long}
\end{align}
The division is exact because $VZ_1\equiv I\bmod x$. Multiplying~\eqref{long} on the left by $V$ proves the identity in~\eqref{inv}. Centering gives the initial bounds, and the following estimates give the induction step.
\[
 \mx{R_{2s+1}}\le n^3\alpha^2/x+n\alpha/2\le n\alpha,\qquad
 \frac{\mx{Z_{2s+1}}}{x^{2s+1}}\le x^{-s-1}+n^2\alpha/x+1/2\le1 .
\]
We store $Z_1$ and the short matrices in~\eqref{short}. The long matrices $Z_s$ appear only in the proof.

\lead{Bounds for reconstruction.}
Take the first lift index $s_0\ge n$ and set $C=R_{s_0}G$ and $E=V^{-1}C$. Then
\[
 J=Z_{s_0}G+x^{s_0}E,\qquad \den E_j=q_j,\qquad
 \mx{E_j}\le 2n\mx{G_j}\le H_j:=2n^2\,2^{h+f_j}.
\]
Multiply~\eqref{inv} on the left by $V^{-1}$ and on the right by $G$ to obtain the first identity. Since $\det V$ is odd, so are the denominators in $E$. Multiplication by $x^{s_0}$ and addition of $Z_{s_0}G$ preserve them. The cofactor bound gives $\mx{V^{-1}}\le(n\alpha)^{n-1}\le x^{s_0}$. Applying this estimate and~\eqref{inv} to $E=(V^{-1}-Z_{s_0})G/x^{s_0}$ gives the last inequality.

The $O(\log(2n))$ steps of~\eqref{short} use $O(h)$-bit entries and cost $\so(n^\theta h)$ in total. By~\eqref{pack}, forming $C$ costs $\so(n^\theta h+n^{\theta-1}\sum_j f_j)$.

\lead{Choosing the precision.}
Let $B'$ have $r'\le n$ columns modulo $2^u$. Write $s(u)$ for the first lift index with $as(u)\ge u$. The index $s_0$ suffices to bound $E$, but a solve may need more precision. If $s(u)>s_0$, for example when $p\gg nh$, continue~\eqref{short} through $s(u)$ and keep $R_{s_0}$ for reconstruction. By~\eqref{inv}, $V^{-1}B'\equiv Z_{s(u)}B'\pmod{2^u}$. Evaluate the right-hand side using~\eqref{long} in the form
\[
 Z_{2i+1}B'= Z_i\bigl(B'+x^iR_iB'\bigr)+x^{2i}W_i B'.
\]
Work modulo $2^u$. Each level uses one recursive call and two products with short factors. By~\eqref{pack}, all $O(\log(2+u/a))$ levels together cost $\so(n^\theta h+n^{\theta-1}r'u)$, including any extension of the lift.

\lead{Grouping the columns.}
For column $j$ take the least $\widehat u_j$ of the form $a2^k$, $k\ge0$, with $\widehat u_j\ge u_j$. Reduce each entry modulo $2^{u_j}$ and pad its least nonnegative representative with leading zeros to $\widehat u_j$ bits. Solve together the columns with equal $\widehat u_j$ and keep the low $u_j$ bits of column $j$. This is valid because $V$ is invertible modulo every power of two, so solving commutes with reduction modulo $2^{u_j}$. The total cost is
\begin{equation}\label{vary}
               \so\left(n^\theta h+n^{\theta-1}\sum_j u_j\right)
\end{equation}
since $\sum_j\widehat u_j=O(na+\sum_j u_j)$ and there are logarithmically many groups. We charge the initial reductions to the input lengths. Corollary~7 of~\cite{BLS} treats $m'$ columns at a common precision $d$ under the condition $m'd=O(n\log(n\mx{V}))$. Our estimate~\eqref{vary} needs no such condition.

\clearpage
\subsubsection{Recovering and certifying the odd part}
Initially all columns are pending. Try $Q=2^t$ for $t=a,2a,4a,\ldots$ until every column is certified. For each pending column, use~\eqref{vary} to compute $E_j=V^{-1}C_j$ modulo the least power of two $N=2^{u_j}>2H_jQ^2$. Thus $u_j=O(h+f_j+t)$.

\lead{Reconstructing one entry.}
For each residue $c$ seek a reduced fraction $z/v$ with
\[
       |z|\le L:=H_jQ,\qquad 1\le v\le Q,\quad v\ \text{odd},
       \qquad z\equiv cv\pmod N .
\]
For $c=0$ return $0/1$. For $0<c<N$ start the extended Euclidean algorithm with $(N,0),(c,1)$. Stop at the first pair $(r,w)$ with $r\le L$, and let $(r',w')$ be its predecessor. Each step is unimodular, so the two pairs form a basis for the integer solutions of the congruence.

We claim that every admissible pair is a multiple of $(r,w)$. Otherwise write $(z,v)=a'(r',w')+b'(r,w)$ with $a'\ne0$. Since $|z|\le L<r'$, the coefficients $a',b'$ have opposite signs. The second coordinates of consecutive pairs alternate in sign, allowing the initial zero. Hence $|w|\le v\le Q$. The determinant of consecutive pairs is $\pm N$, giving the contradiction
\[
                  N\le |a'|N=|zw-vr|\le 2LQ<N .
\]
It suffices, then, to reduce $r/w$ to lowest terms with positive denominator and check the bounds, parity and congruence.

\lead{Cost of the stopping rule.}
The fast partial extended Euclidean algorithm of Wang and Pan~\cite[Theorem~4.2 and Remark~4.3(ii)]{WP} with threshold $L+1$ stops at $r'\ge L+1>r$. Its unimodular transformation gives the coefficients $w',w$ of $c$. The cost is $\so(u_j)$ including the final checks, even if reconstruction fails.

\lead{Certifying a column.}
Reject the column for this round as soon as an entry fails or the running least common multiple $q$ of the denominators exceeds $Q$. Otherwise multiply the candidate column by $q$ to get an integer vector $N_j$. Accept exactly when
\[
                       VN_j=qC_j .
\]
Nonsingularity forces $N_j/q=E_j$. Since each fraction is reduced, the least common multiple is $q=q_j$. Conversely, if $q_j\le Q$, the true fractions satisfy the bounds and the column passes. Early rejection keeps every operand within $O(h+f_j+t)$ bits even on failed guesses.

\lead{Cost of all rounds.}
For $t>a$, every pending column failed at $t/2$, so $q_j>2^{t/2}$ and $t<2\log_2 q_j$. In the first round $t=a=\Theta(h)$. Thus in every round the pending set $P_t$ satisfies
\[
 \sum_{j\in P_t}(h+f_j+t)
        =O\left(nh+\sum_j\bit(\delta_j)\right).
\]
Since $q_j$ divides $|\det V|$ and $\log|\det V|=O(nh)$, there are $O(\log(2n))$ rounds. Batch the certificate products by~\eqref{pack} and the solves by~\eqref{vary}. Each round costs $\so(n^\theta h+n^{\theta-1}\sum_j\bit(\delta_j))$, including $n$ scalar reconstructions per pending column.

\lead{Combining the residues.}
The accepted numerator is $N_j=q_jE_j$. The identity $J=Z_{s_0}G+x^{s_0}E$ gives
\[
          q_jJ_j\equiv(x^{s_0}\bmod q_j)N_j\pmod{q_j}.
\]
Compute the odd residues by modular powering, using zero for $q_j=1$. For the power of two, apply~\eqref{vary} to $G$ at precisions $p+f_j$, extending the lift as needed. This gives all $J_j\bmod 2^{p+f_j}$ in $\so(n^\theta(h+p)+n^{\theta-1}\sum_j f_j)$ time. Multiply by $q_j$ and combine the two residues by the Chinese remainder theorem. The result is $\delta_j X_j=q_jJ_j$ modulo $2^{p+f_j}q_j=K\delta_j$. The scalar work costs $\so(n\sum_j(h+p+\bit(\delta_j)))$ and fits the claimed bound since $r\le n$ and $\theta>2$.\nobreak\hfill$\square$

\clearpage
\subsection{Proof of Theorem~\ref{thm:basis} for loose reduction}\label{sec:bLoose}
Apply Lemma~\ref{lem:residue} to $X=A^{-1}B$ with $K=4$. For column $j$, write $\delta=\den X_j$ and let $P_j$ represent $\delta X_j$ modulo $4\delta$. Define the integer matrix $N$ by
\[
 N_{ij}=
 \begin{cases}
 -\ctr_\delta(-P_{ij}) & i<j,\\
 \ctr_{4\delta}(P_{ij}) & i=j,\\
 0 & i>j .
 \end{cases}
\]
Above the diagonal the first case chooses the representative in $(-\delta/2,\delta/2]$, including the prescribed endpoint at a tie. On the diagonal, $0<|X_{jj}|=1/|H_{jj}|\le1$, so centering modulo $4\delta$ recovers $\delta X_{jj}$ exactly. Thus $N_j=\delta(X-Y)_j$ and the output column is $AN_j/\delta$.

The divisions are exact because $A(X-Y)=B-AY=B(I-HY)$. Since $I-HY$ is integral unit upper triangular, the basis retains the prefix lattices and Gram--Schmidt vectors of $B$.

Each entry of column $N_j$ has $O(1+\bit(\delta))$ bits. By~\eqref{pack} the product and divisions fit the $\so(n^\theta(h+\lambda_L))$ bound of Lemma~\ref{lem:residue}.\hfill$\square$

\subsection{Proof of Theorem~\ref{thm:basis} for size reduction}\label{sec:bSize}
\subsubsection{The projection pass}
At node $v$, project away the span of all earlier columns outside $v$. Denote the two projected blocks by $L_0,R_0$. Since $A=WU$,
\[
 L_0=W_LU_{LL},\qquad R_0=W_LU_{LR}+W_RU_{RR}.
\]
The residual $R_0-L_0F_v=W_RU_{RR}$ is orthogonal to $L_0$, so
\begin{equation}\label{normal}
                    (L_0\tr L_0)F_v=L_0\tr R_0.
\end{equation}
For the prefix $P$ ending at $L$, the same argument gives $(A_P\tr A_P)^{-1}A_P\tr A_R=U_{PP}^{-1}U_{PR}$. By triangularity the last $|L|$ rows equal $F_v$. Hence $d_v$ divides $\det(A_P\tr A_P)$, and Hadamard's inequality gives $\bit(d_v)=O(nh)$.

\lead{Scaling the projections.}
Start with scale $D=1$. At each node the scaled blocks $L'=DL_0$ and $R'=DR_0$ are integral. Each column has norm below $D\sqrt n\,2^b$, so the entries of $(L')\tr L'$ and $(L')\tr R'$ have magnitude below $D^2n2^{2b}$. Apply Lemma~\ref{lem:residue} to these matrices with
\[
 h_v=2\bigl(b+\bit(D)\bigr)+\ceil{\log_2(2n)},\qquad
 p_v=\lfloor\log_2(2Dn2^b)\rfloor+1,\qquad K=2^{p_v}.
\]
The common factor $D^2$ cancels in~\eqref{normal}. Both parameters are known before the solve and are $O(h+\bit(D))$. Since $|R|\le |L|+1$, at most two batches suffice.

Let $d=d_v$ be the least common multiple of the column denominators $\delta_j$. Multiply residue column $j$ by $d/\delta_j$ to get $N\equiv dF_v\bmod dK$. Send $L'$ to the left child at scale $D$. For the right child use scale $Dd$ and compute
\[
        \ctr_{dK}(dR'-L'N)=Dd(R_0-L_0F_v).
\]
The two sides agree modulo $dK$. Orthogonal projection bounds each column norm of $R_0-L_0F_v$ by $\sqrt n\,2^b$. Since $K>2Dn2^b$, every entry on the right has magnitude below $dK/2$. Centering therefore recovers the right-hand side exactly.

\lead{From the leaves to the triangular matrix.}
Leaf $i$ gives $z_i=D_iw_i$, where $w_i$ is column $i$ of $W$. This pass uses a new row scaling for $T$. Orthogonality gives
\begin{equation}\label{tri}
       r_i=z_i\tr z_i>0,\qquad T_{i,:}=D_i z_i\tr A=r_i U_{i,:}.
\end{equation}
Thus $T$ is integral upper triangular and $T_{LL}^{-1}T_{LR}=F_v$ at every split.

\clearpage
\subsubsection{The division pass}
For the block $T_v=T_{vv}$, let $\mathcal Q_v(E)$ be the integer quotient $Q$ that places row $i$ of $E-T_vQ$ entrywise in $[-r_i/2,r_i/2)$. Descending division with ties rounded up gives a unique $Q$. Hence
\begin{equation}\label{shift}
           \mathcal Q_v(E+T_vZ)=\mathcal Q_v(E)+Z
                 \qquad\text{for integral } Z .
\end{equation}
At the root set $E=T-\diag(r_i)$. The quotient $Q$ is strictly upper triangular. Since $T(I-Q)=\diag(r_i)+E-TQ$, equation~\eqref{tri} gives $S=I-Q$.

\lead{Recursion.}
Given an integer matrix $E$ and $m\ge1$, compute $\mathcal Q_v(E)\bmod m$. At a leaf round $E/r_i$ and reduce modulo $m$. Otherwise split $E$ into row blocks $E_L,E_R$.
\begin{enumerate}
\setlength\itemsep{1pt}\setlength\parskip{0pt}
\item Obtain $Q'_R=\mathcal Q_R(E_R)\bmod md_v$, with entries in $[0,md_v)$.
\item Call the left child on the exact matrix $E_L-T_{LR}Q'_R$ with modulus $m$. Stack its answer above $Q'_R\bmod m$.
\end{enumerate}
Writing $Q'_R=\mathcal Q_R(E_R)+md_v Z$ changes the left input by
\[
              -md_vT_{LR}Z=-mT_{LL}(d_vF_v)Z .
\]
Since $d_v F_v$ is integral, the translation rule~\eqref{shift} leaves the left quotient unchanged modulo $m$.

\lead{Recovery.}
Let $M_0=2^{2b+\ceil{\log_2(2n)}}$ and take $\overline Q$ modulo $M_0$ at the root. Since $\mx{US}\le1$,
\[
 \nrm{(AS)_j}^2
      =\sum_{i\le j}(US)_{ij}^2\nrm{w_i}^2
      \le\sum_{i\le j}\nrm{w_i}^2<n^2 2^{2b}\le(M_0/2)^2.
\]
Hence $\ctr_{M_0}(A(I-\overline Q))=AS$ for every representative $\overline Q$.

\lead{Cost of both passes.}
Give leaf $i$ weight $a_i=h+\sum_{v\ni i}\bit(d_v)$, summing over its internal ancestors. Let $c_v$ be $h$ plus the sum from the root through $v$. Then
\[
   \sum_i a_i=n(h+\lambda_S),\qquad
   k_v c_v\le\sum_{i\in v} a_i.
\]
Both $D$ and $m/M_0$ are products of $d_u$ over right turns above $v$. Thus $d_vK$ and $md_v$ have $O(c_v)$ bits. At an internal node of width $k=k_v$ each pass costs
\begin{equation}\label{node}
               \so\left(n k^{\theta-2}\sum_{i\in v}a_i\right).
\end{equation}

\lead{Projection.}
The scale $D$ fixes $h_v,p_v$. Only the analysis uses $c_v$. All denominators divide $d_v$, so Lemma~\ref{lem:residue} costs $\so(k^\theta c_v)$. The least common multiple and rescaling of the $|L|\times|R|$ residue matrix cost $\so(k^2c_v)$. Scaling and centering the $n\times|R|$ block cost $\so(nkc_v)$. Products in blocks of width $k$ cost $\so((n/k)k^\theta c_v)$, covering all these terms. Thus $kc_v\le\sum_{i\in v}a_i$ gives~\eqref{node}.

\lead{Division.}
Row $i$ of $T$ has $O(a_i)$-bit entries by~\eqref{tri}. At any ancestor $v$ of $i$, $c_v\le a_i$ bounds each product in the update by $O(a_i)$ bits. Each sum has at most $n$ terms per level and $O(n\log(2n))$ in all. The extra $O(\log(2n))$ bits fit within the bound since $a_i\ge h$. Row $i$ therefore retains $O(a_i)$-bit entries.

Split $Q'_R$ into panels of $k$ columns. With digit width $c_v$, the row estimate in~\eqref{pack} bounds the cost of $T_{LR}Q'_R$ by
\[
 \so\left(\frac nk\left(k^\theta c_v+k^{\theta-1}\sum_{i\in v}a_i\right)\right),
\]
which again gives~\eqref{node}.

\lead{Total.} Nodes at each depth are disjoint and $k^{\theta-2}\le n^{\theta-2}$. Summing~\eqref{node} over $O(\log(2n))$ levels gives $\so(n^{\theta-1}\sum_i a_i)$. Forming $T$ by~\eqref{pack}, dividing at the leaves and recovering the basis fit this bound. Since $\sum_i a_i=n(h+\lambda_S)$, the total is $\so(n^\theta(h+\lambda_S))$.\hfill$\square$

\clearpage
\subsection{How denominator lengths affect the bound}\label{sec:cases}
Theorem~\ref{thm:basis} gives $\so(n^{9/4+\varepsilon}b)$ bit operations whenever the relevant average is $\so(h)$. The adjugate formula gives a sufficient condition for each reduction.

\begin{itemize}
\setlength\itemsep{2pt}\setlength\parskip{0pt}
\item For loose reduction, each $\den X_j$ divides $|\det H|=|\det A|/|\det B|$. Thus an $O(h)$-bit determinant ratio suffices.
\item For size reduction with upper triangular $A$, the Gram--Schmidt vectors are $w_i=A_{ii}e_i$. Hence $F_v=A_{LL}^{-1}A_{LR}$, so $d_v$ divides $|\det A_{LL}|$ and therefore $|\det A|$. An $O(h)$-bit determinant suffices because each path has $O(\log n)$ levels.
\end{itemize}

\lead{Small denominators and large coefficient matrices.}
Let $J$ be the first superdiagonal shift and put $t=2^{b-1}$ for $b\ge2$. For $A=I-tJ$ and $B=I$, all denominators are one, so $\lambda_L=\lambda_S=0$. The size-reduced basis is $I$ and the loose-reduced basis is $A$. Since $(A^{-1})_{ij}=t^{j-i}$ for $i\le j$, both $S=A^{-1}$ and $Y=A^{-1}-I$ require $\Omega(n^3b)$ bits. The matrix that changes $B$ into the loose-reduced basis is simply $I-HY=A$.

\lead{Large denominators at fixed input precision.}
Now take $A=tI+J$ and $B=I$. The finite geometric expansion of $A^{-1}$ gives $\den X_j=t^j$. For size reduction, $U=I+J/t$. At the root split after $k=\lfloor n/2\rfloor\ge1$ columns, the first entry of $F_v$ is $(-1)^{k-1}t^{-k}$. Consequently,
\[
        \lambda_L=(n+1)(b-1)/2,\qquad \lambda_S\ge k(b-1).
\]
Thus neither $\lambda_L$ nor $\lambda_S$ is uniformly $\so(b)$. Section~\ref{sec:outlook} explains what this implies for the upper bound in Theorem~\ref{thm:basis}.

\lead{Why the triangular hypothesis matters.}
Take $A=I+tJ\tr$ and $B=A$. Then $\det A=1$ and $\lambda_L=0$. At the root, $L_0\tr L_0$ has diagonal $1+t^2$ and adjacent off-diagonals $t$. Its determinant is $\Delta_k=\sum_{i=0}^k t^{2i}$ by the tridiagonal recurrence. The first column of $L_0\tr R_0$ is $t e_k$. Cofactor expansion gives $(F_v)_{11}=(-1)^{k-1}t^k/\Delta_k$. Since $\Delta_k\equiv1\bmod t$, this fraction is reduced. The root alone contributes at least $2k(b-1)$ to $\lambda_S$.

\lead{Matrix multiplication as a special case.}
Let $D,E$ be arbitrary $r\times r$ integer matrices of magnitude below $2^b$. Choose the least power of two $m>2r\,2^{2b}$. Set $B=I_{3r}$ and
\[
 A=\begin{pmatrix}mI&D&0\\0&I&E\\0&0&I\end{pmatrix},
 \qquad
 A^{-1}=\begin{pmatrix}I/m&-D/m&DE/m\\0&I&-E\\0&0&I\end{pmatrix}.
\]
Size reduction subtracts the middle block times $E$ from the last block, giving top-right block $-DE$. All off-diagonal coefficients now have magnitude below $1/2$ since $\mx{DE}<r2^{2b}$. For loose reduction only $Y_{23}=-E$ can be nonzero in block notation, giving top-right block $DE$. All column denominators divide $m$. For every contiguous $L$, triangularity gives $A_{LL}^{-1}=(A^{-1})_{LL}$. Hence $mF_v=mA_{LL}^{-1}A_{LR}$ is integral at every split. Both parameters are $\so(b+\log r)$. This embeds matrix multiplication in either task with dimension $3r$ and $O(b+\log r)$-bit entries. The embedding alone proves neither a cubic lower bound nor one of order $n^{9/4}$.

\clearpage
\subsection{Exact arithmetic checks}\label{sec:checks}
We checked both reduced bases against independent calculations in exact arithmetic. The tests cover the identities used in the proofs. The complexity estimates follow from the analysis above.

\lead{Size reduction.}
The first script compares scaled projections with rational projections and recursive quotients with direct descending division. It also adds multiples of $md_v$ to the right child's representatives. By~\eqref{shift}, the left quotient must remain unchanged modulo $m$. Some projection tests use rectangular inputs. Theorem~\ref{thm:basis} concerns square inputs.

\lead{Loose reduction.}
The second script generates $A=BH$ and saves $H$ for an independent triangular solve. Two implementations receive only $A$ and $B$. The first uses a reduced $2$-massager of $A\tr$ as in Lemma~\ref{lem:residue}. The second uses a reduced $2$-massager of $A$. Both check the least column denominators, the residues modulo $4\delta_j$ and the final basis.

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & Size reduction & Loose reduction\\
\midrule
Inputs & 844 & 409\\
Columns & 2,512 & 1,185\\
Positive half-ties & 122 & 68\\
Negative half-ties & 158 & 63\\
Largest quotient length in bits & 1,025 & 704\\
\bottomrule
\end{tabular}
\end{center}
\noindent
All checks passed. Of the 1,668 splits in the size-reduction tests, 1,132 had $d_v>1$. Column denominators varied in length on 272 loose-reduction inputs. The largest spread was 779 bits. The table counts each loose-reduction input once.

\lead{Reproduction.}
With Node.js 18 or later, run both commands in the directory containing the test scripts.
\begin{quote}\small
\verb|node Basis-Only-Reduction-Checks.js|\\
\verb|node Basis-Only-Reduction-Residues.js|
\end{quote}

\section{Conclusions and open questions}\label{sec:outlook}
For full column rank and fixed column order, our algorithms for exact QR and GSO are worst-case optimal up to polylogarithmic factors when the entries are written separately. On square inputs the same conclusion holds for size reduction with $S$ or $\widehat U$ and for loose reduction with $X$ or $Y$.

\lead{Dependence on denominator lengths.}
For the basis alone, Theorem~\ref{thm:basis} gives $\so(n^{9/4+\varepsilon}b)$ bit operations when $\lambda=\so(b)$. Section~\ref{sec:cases} shows that both $\lambda_S$ and $\lambda_L$ can grow at least linearly with $n$ even for fixed $b\ge2$. Thus the parameterized upper bound gives no uniform subcubic guarantee.

The column denominators and residues returned by Lemma~\ref{lem:residue} are intermediate data in Theorem~\ref{thm:basis}. An algorithm that returns only the reduced basis need not output them. The examples therefore establish no lower bound on the cost of computing the basis alone. It remains open whether the dependence on $\lambda$ is intrinsic to either problem or whether a sharper analysis or a different algorithm could remove it.

\lead{Uniform complexity.}
For each reduction, can we compute the basis alone in $\so(n^{3-\delta}b)$ deterministic bit operations for some fixed $\delta>0$ on all square inputs? The stronger target is $\so(n^{9/4+\varepsilon}b)$ for every fixed $\varepsilon>0$.

\lead{Unknown rank.}
Can we compute compact QR and GSO in $\so((mn+(m+n)r^2)b)$ deterministic bit operations for every unknown rank $r$? Theorem~\ref{thm:rank}(ii) attains this target when $r^{4-\theta}\ge\min(m,n)$. At $m=n=N$ and $r=\lfloor\sqrt N\rfloor$, its profile and initialization bound is $\so_\varepsilon(N^{17/8+\varepsilon/2}b)$, while the target is $\so(N^2b)$.
\clearpage
\lead{Disclosure of AI assistance.}
OpenAI's ChatGPT assisted with algorithm development, proof analysis, computational checks, literature searches and preparation of this manuscript. The results have not undergone independent peer review.

\end{document}